\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,tikz}
\usepackage{hyperref}
\hypersetup{
  colorlinks,
  linkcolor={red!50!black},
  citecolor={blue!50!black},
  urlcolor={blue!75!black},
  pdftitle={A positive partition refinement of Kac polynomials},
  pdfauthor={Jiarui Fei}
}

\newtheorem{theorem}{Theorem}[section]
\renewcommand{\thetheorem}{\ifnum\value{section}>0 \thesection.\fi\arabic{theorem}}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\qbin}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}}
\newcommand{\Psp}{\mathcal P}
\newcommand{\E}{\mathcal E}
\newcommand{\Spec}{\operatorname{ev}}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}

\newcommand{\cW}{\mathcal W}
\newcommand{\cK}{\mathcal K}
\newcommand{\sU}{\mathsf U}
\newcommand{\sym}{\operatorname{Sym}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Log}{\operatorname{Log}_{\rm pl}}
\newcommand{\sh}[1]{\langle #1\rangle}
\newcommand{\dvec}{\mathbf d}
\newcommand{\parts}{\operatorname{Par}}
\numberwithin{equation}{section}
\renewcommand{\theequation}{\ifnum\value{section}>0 \thesection.\fi\arabic{equation}}
\allowdisplaybreaks
\newcommand{\TT}{\mathsf T}
\newcommand{\ZZ}{\mathsf Z}
\newcommand{\bX}{\mathbf X}
\newcommand{\bnu}{\boldsymbol\nu}
\newcommand{\brho}{\boldsymbol\rho}

\newcommand{\g}{\mathfrak g}
\newcommand{\nn}{\mathfrak n}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\cT}{\mathcal T}
\newcommand{\cV}{\mathcal V}

\newcommand{\eps}{\varepsilon}
\begin{document}
\title[A positive partition refinement of Kac polynomials]{A Positive Partition Refinement of Kac Polynomials}
\author{Jiarui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by the National Natural Science Foundation of China (No. 12571038).}
\date{}
\begin{abstract}
We refine the Kac polynomial of a finite quiver by recording the partitions at the vertices with loops in Hua's formula. We prove that each summand has nonnegative integer coefficients. More precisely, it is the Hilbert series of a space of polynomials defined by graph cuts and vanishing conditions along diagonals, with the grading reversed and shifted. Iterated residues give a perfect pairing between the component in the highest degree allowed by the cuts and a multigraded component of the Borcherds--Bozec Lie algebra. For loopless quivers this gives elementary proofs of Kac's positivity and constant-term conjectures from Hua's formula. In general we give a root criterion for each summand to be nonzero and determine its lowest term. We construct graded integrable modules for the Kac--Moody algebra of the full subquiver on the vertices without loops. We also realize the summands as characters of successive quotients of a filtration of the Bogomol'nyi--Prasad--Sommerfield (BPS) cohomology of the tripled quiver. The filtration is compatible with the Lie bracket and the equivariant Kac--Moody action.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}
Let $Q$ be a finite quiver with vertex set $Q_0$ and arrow set $Q_1$.
We allow loops and multiple arrows. A representation of $Q$ assigns
a finite-dimensional vector space to each vertex and a linear map
to each arrow. Its \emph{dimension vector} is the tuple of dimensions
$d=(d_i)_{i\in Q_0}$, with $d_i\in\N=\{0,1,\ldots\}$. We call a
vertex \emph{occupied} if it belongs to the \emph{support}
$\{i\in Q_0:d_i>0\}$ of $d$.

A representation is \emph{absolutely indecomposable} if it remains
indecomposable over an algebraic closure of the ground field. For
$d\ne0$, the \emph{Kac polynomial} $A_{Q,d}(q)$ counts the isomorphism
classes of absolutely indecomposable representations of dimension
$d$ over the field $\mathbb F_q$ of $q$ elements, for every prime
power $q$ \cite{KacGraphs}.

Kac conjectured that all coefficients of $A_{Q,d}$ are nonnegative
and that, for a loopless quiver, the constant term equals the \emph{root
multiplicity} of $d$ in the corresponding Kac--Moody algebra.
We identify $d$ with the corresponding sum of simple roots. Its
multiplicity is the dimension of the root space, taken to be zero
if the sum is not a root.
Crawley-Boevey and Van den Bergh proved both conjectures for
loopless quivers when the coordinates of $d$ are relatively prime
\cite{CBVdB}. Hausel proved the constant-term conjecture
\cite{Hausel}, and Hausel, Letellier, and Rodriguez-Villegas proved
positivity \cite{HLRV}. Davison gave another proof of positivity
\cite{DavisonPurity}.

Our starting point is Hua's formula \cite[Theorems~4.6 and~4.9]{HuaCount}. It expresses
the generating series of the Kac polynomials as $q-1$ times the
\emph{plethystic logarithm} of a sum over partitions. We give a
common proof of the two conjectures by interpreting this logarithm
in terms of polynomials on the vertices of a graph. Translating
sets of variables independently allows us to separate the products
from the generators. Up to a common translation coordinate, the
generators satisfy degree bounds determined by the cuts of the graph.
In the highest degree allowed by these bounds, division by the product
of the edge differences gives a sum of fractions indexed by spanning trees. Residues along the
edges of a tree recover the defining relations of the Lie algebra.

The argument gives more information when $Q$ has loops. We can
follow the contribution of each partition at a vertex with loops
through the logarithm. Consider a triangle with one arrow on each
side and a loop at the first vertex. Give all three vertices
dimension two. The partitions $(2)$ and $(1,1)$ at the first
vertex give the two summands
\[
\begin{array}{c|l}
  (2)&3q+2q^2+q^3\\
  (1,1)&4q^2+5q^3+2q^4+q^5.
 \end{array}
\]
The lowest coefficients $3$ and $4$ are the dimensions of two
homogeneous components of a single root space in the
\emph{Borcherds--Bozec Lie algebra} of the quiver. The ordinary Kac
polynomial recovers the first of these dimensions as the coefficient
of $q$. In degree two, however, the contribution of $4$ from
$(1,1)$ is added to the contribution of $2$ from $(2)$.

\subsection*{The graph formula}
Write $g_i$ for the number of loops at $i$ and $c_{ij}$ for the total
number of arrows between distinct vertices $i,j$, in both directions.
Following the terminology for generalized Kac--Moody algebras, we
call the vertices in $I=\{i:g_i>0\}$ \emph{imaginary} and those in
$J=Q_0\setminus I$ \emph{real}. We write $d_I$ and $e=d_J$ for the
restrictions of $d$ to these sets.

A \emph{partition} $\rho$ of $n$, written $\rho\vdash n$, is a weakly
decreasing list of positive integers with sum $|\rho|=n$. Its
\emph{length} $\ell(\rho)$ is the number of parts. We write $(k^a)$
for $a$ copies of $k$ and $\parts(n)$ for the set of partitions
of $n$, with $\parts(0)=\{\varnothing\}$. The \emph{Young diagram}
of $\rho$ has $\rho_a$ boxes in its $a$th row, aligned on the left.
Its column lengths form the \emph{conjugate partition} $\rho'$.

A \emph{label} for $d$ is a tuple $\lambda=(\lambda_i)_{i\in I}$ in
$\mathcal D(d)=\prod_{i\in I}\parts(d_i)$. In Hua's series we mark
a part of size $k$ at $i\in I$ by a variable $z_{i,k}$. At the real
vertices we record only the dimensions. We call the coefficients
obtained after taking the logarithm and multiplying by $q-1$ the
\emph{marked coefficients} $A_{Q,\lambda,e}(q)$. We say that
$\lambda$ \emph{occurs} if $A_{Q,\lambda,e}\ne0$. By
\eqref{eq:marked} and \eqref{eq:collapse},
\[ A_{Q,d}(q)=\sum_{\lambda\in\mathcal D(d)} A_{Q,\lambda,e}(q). \]
Marking the partitions at real vertices as well can give negative
powers of $q$. For example, for a single vertex without arrows,
the partition $(2)$ would contribute $q^{-1}$, although the Kac
polynomial in dimension two is zero.

To a pair $(\lambda,e)$ we associate a loopless multigraph $G$,
which we call the \emph{occurrence graph}.
For each part $k$ of $\lambda_i$ we take a vertex of \emph{type}
$(i,k)$, and for each $j\in J$ we take $e_j$ vertices of type $j$.
We call these vertices \emph{occurrences} to distinguish repeated
parts. An occurrence of type $(i,k)$ has \emph{color} $i$ and
\emph{length} $k$. An occurrence of type $j$ has color $j$ and
length one. The subgraph induced by the occurrences of imaginary
colors is the \emph{core}. Between two distinct occurrences of
lengths $a,b$ we draw $c_{ij}\min(a,b)$ edges if their colors $i,j$
are distinct, and $2(g_i-1)\min(a,b)$ edges if they have the same
imaginary color $i$. There are no edges within a real color.

Write $V(G)$ and $E(G)$ for the vertex and edge sets, counting
parallel edges separately, and set $b(G)=|E(G)|-|V(G)|+1$.
We work over the rational numbers $\Q$ and assign a variable
$\xi_v$ of degree one to each vertex $v$.
The \emph{central zonotopal space} of $G$ is the $\Q$-span of the
products of differences $\xi_v-\xi_w$ over sets of edges $vw$ whose
deletion leaves $G$ connected. It is zero for a disconnected graph.
For a connected graph it is concentrated in degrees $0$ through
$b(G)$, since the complement of a deleted set contains a spanning
tree. In this space we take invariants under permutations of
occurrences of each type and impose the diagonal vanishing conditions
of \eqref{eq:wheel0}. For instance, if $a$ variables at $j\in J$ are set
equal to $Y$ and $x$ belongs to a part $k$ at $i\in I$, the
specialized polynomial must be divisible by
$(Y-x)^{c_{ij}\max(a-k,0)}$. We denote the resulting space by $\cK_{\lambda,e}$.

Write $V[r]$ for the degree-$r$ component of a graded space $V$.
When all these components are finite dimensional, we write
$\Hilb(V;t)=\sum_r(\dim V[r])t^r$ for its \emph{Hilbert series}.
The shift in our formula and its minimum over the labels are
\[ \beta_\lambda=\sum_{i\in I}\big((g_i-1)d_i+\ell(\lambda_i)\big),\qquad \nu_Q(d)=\sum_{\substack{i\in I\\d_i>0}}\big((g_i-1)d_i+1\big). \]

Bozec introduced a quantum group with generators indexed by the
positive multiples of imaginary simple roots \cite{Bozec}. In the
positive part $\nn_Q^{\rm BB,+}$ of the Borcherds--Bozec Lie
algebra, there is a generator $\mathsf{u}_j$ for each $j\in J$ and a generator
$\mathsf{u}_{i,k}$ for each $i\in I$ and $k\ge1$ \cite[\S7.6.1]{DHS}.
The defining relations preserve the number of occurrences of each
generator in a Lie word. We call the vector of these numbers its
\emph{content}. The content $\gamma$ associated to $(\lambda,e)$
records $e_j$ for $\mathsf{u}_j$ and the multiplicity of $k$ in $\lambda_i$
for $\mathsf{u}_{i,k}$. Write $\nn_Q^{\rm BB,+}[\gamma]$ for the corresponding
homogeneous component. We use $[q^r]$ to extract the coefficient
of $q^r$.

\begin{theorem}\label{thm:graph}
For every nonzero content $\gamma$ we have
\begin{equation}\label{eq:mainformula}
 \Phi_{\lambda,e}(q):=q^{-\beta_\lambda}A_{Q,\lambda,e}(q)
   = q^{b(G)}\Hilb(\cK_{\lambda,e};q^{-1})\in\N[q].
\end{equation}
There is a perfect pairing between $\cK_{\lambda,e}[b(G)]$ and
$\nn_Q^{\rm BB,+}[\gamma]$. In particular,
\begin{equation}\label{eq:mainbottom}
 [q^{\beta_\lambda}] A_{Q,\lambda,e}(q)
    =\dim\nn_Q^{\rm BB,+}[\gamma].
\end{equation}
\end{theorem}

For a loopless quiver there is only one label and $\beta_\lambda=0$.
In this case \eqref{eq:mainformula} and \eqref{eq:mainbottom} give
positivity and the constant-term formula, respectively. At the
opposite extreme, if every vertex has a loop, there are no diagonal
conditions. Rodriguez-Villegas studied the refinement for a quiver
with one vertex \cite{RodriguezVillegas}. For quivers with a loop
at every vertex, usually called quivers \emph{with enough loops},
Mozgovoy proved positivity of the refinement
\cite[Theorem~5.1]{Moz}. Hua gave another proof using auxiliary
quivers \cite{Hua}. In this case \eqref{eq:mainformula} agrees
with the formula of Reineke, Rhoades, and Tewari for symmetric
quivers \cite{RRT}. As soon as there are real vertices, the cut
bounds alone may give a nonzero space even for a nonroot.
We give an example at the end of Section~\ref{sec:marked}.

\subsection*{Support and valuation}
Suppose $d_I\ne0$. We associate a loopless quiver $Q^\flat_\lambda$
to $\lambda$ as follows. Start with the full subquiver $P=Q|_J$
on the real vertices. Adjoin one vertex for each vertex of the
core and orient the edges of the core arbitrarily. Join each new
vertex of type $(i,k)$ to $j\in J$ by $kc_{ij}$ arrows in either
direction. The dimension vector $(\mathbf1,e)$ assigns dimension
one to each new vertex and agrees with $e$ on $J$.

For $j\in J$ the simple \emph{reflection at $j$} fixes all coordinates
except $e_j$, which it replaces by
$\sum_{i\in I}d_ic_{ij}+\sum_{l\in J\setminus\{j\}}c_{lj}e_l-e_j$.
We allow the empty sequence of reflections. By the \emph{valuation}
of a nonzero polynomial we mean its order of vanishing at zero.

\begin{samepage}
\begin{theorem}\label{thm:support}
For a nonempty core we have the coefficientwise inequalities
\[ 0\le\Phi_{\lambda,e}(q)\le A_{Q^\flat_\lambda,(\mathbf1,e)}(q). \]
Moreover, $\Phi_{\lambda,e}$ vanishes if and only if
$A_{Q^\flat_\lambda,(\mathbf1,e)}$ vanishes. Thus $A_{Q,\lambda,e}$
is nonzero precisely when $(\mathbf1,e)$ is a positive root of
the Kac--Moody algebra of $Q^\flat_\lambda$.\par\nopagebreak
Every nonzero $A_{Q,\lambda,e}$ has valuation $\beta_\lambda$
except in the following case. The core consists of at least two
occurrences of a single type $(i,k)$ with $g_i>1$, and a sequence
of reflections at vertices in $J$ takes $e$ to zero. In this case
the lowest term is $q^{\beta_\lambda+1}$.
\end{theorem}
\end{samepage}

For instance, at a single vertex with two loops, the summand for
$(1,1)$ is $q^5$, although $\beta_{(1,1)}=4$. In Section~\ref{sec:support}
we give a terminating test for nonvanishing using only reflections
and connectivity. If every nonempty $\lambda_i$ has one part,
$Q^\flat_\lambda$ is the \emph{compression} of $Q$ along $d$ in
\cite{First}, up to vertices of dimension zero. This is the unique
label for which $\beta_\lambda=\nu_Q(d)$. By Corollary~\ref{cor:alllabels} its
summand is nonzero whenever $A_{Q,d}\ne0$. This recovers the lowest-term formula of \cite{First}.

\subsection*{Graded characters}
We prove Theorem~\ref{thm:support} by varying $e$ with $\lambda$
fixed. Let $\g_P$ be the symmetric Kac--Moody algebra of $P$, with
simple roots $\alpha_j$ and fundamental weights $\omega_j$. We take
the full Cartan subalgebra, so the simple roots are linearly independent.
Write
\[ \alpha(e)=\sum_{j\in J}e_j\alpha_j,\qquad \Lambda=\sum_{j\in J}\Big(\sum_{i\in I}d_i c_{ij}\Big)\omega_j. \]
We write $\ch$ for the character of a weight module and $\ch_q$ for
its \emph{graded character}. In the latter, the coefficient of the
formal exponential $\mathrm e^\mu$ is the Hilbert series of the
weight space of weight $\mu$. We use \emph{category $\mathcal O$} in the
sense of \cite[Chapter~9]{Kac}. Its objects are weight modules with
finite-dimensional weight spaces and weights in a finite union of
sets of the form $\mu-\sum_{j\in J}\N\alpha_j$. Such a module is
\emph{integrable} if the simple raising and lowering operators act
locally nilpotently.

A \emph{nilpotent framing} on $P$ assigns to each vertex $j$ a vector
space with a nilpotent endomorphism of Jordan type $\nu_j$. Its
\emph{normalized framing series} $\TT_{\bnu}(\bX;q)$ is the ratio of
the framed and unframed Hua series in \eqref{eq:framing}, where
$\bnu=(\nu_j)_{j\in J}$ and $\bX=(X_j)_{j\in J}$. Write
$\Lambda(\bnu)=\sum_{j\in J}|\nu_j|\omega_j$.
For partitions of the same size, we say that $\nu$ \emph{dominates}
$\rho$, written $\rho\le\nu$, if
$\sum_{a=1}^r\rho_a\le\sum_{a=1}^r\nu_a$ for all $r\ge1$.
We extend partitions by zeros and order tuples componentwise.

\begin{theorem}\label{thm:action}
For a fixed label with nonempty core, the series
\[ \sum_{e\in\N^J}\Phi_{\lambda,e}(q)\,\mathrm e^{\Lambda-\alpha(e)} \]
is the graded character of an integrable $\g_P$-module in
category $\mathcal O$. For each framing $\bnu$ there is an
integrable module $V(\bnu)$ in the same category with
\[ \ch_q V(\bnu)=\mathrm e^{\Lambda(\bnu)}\TT_{\bnu}\big((\mathrm e^{-\alpha_j})_{j\in J};q\big). \]
If $\brho=(\rho_j)_{j\in J}\le\bnu$, then $V(\bnu)$ embeds in $V(\brho)$ as a
graded submodule.
\end{theorem}

The raising operators extract coefficients of the highest powers
allowed by the cut bounds on individual variables. Decreasing
these bounds by one singles out the highest-weight vectors
(Corollary~\ref{cor:highest}). In particular, the graded character
of $V(\brho)/V(\bnu)$ is a nonnegative combination of irreducible
characters in each degree when $\brho\le\bnu$.

For a connected core, Corollary~\ref{cor:connected} gives a second
criterion for nonvanishing. The summand $A_{Q,\lambda,e}$ is nonzero
precisely when $\Lambda-\alpha(e)$ is a weight of the irreducible
integrable module of highest weight $\Lambda$.

\subsection*{The partition filtration}
The \emph{tripled quiver} of $Q$ is obtained by adjoining a reverse
arrow for each arrow of $Q$ and one new loop at every vertex.
With its canonical potential, it has a Bogomol'nyi--Prasad--Sommerfield
(BPS) Lie algebra whose graded dimensions are given by the Kac
polynomials \cite{DHS}. We show that the partition labels define
a filtration of this Lie algebra and that the marked coefficients
are the characters of its successive quotients.

We use the polynomial realization of Jindal and Negu\c{t} \cite{JN}.
Write $\E_d$ for the full equivariant BPS space in dimension $d$.
Its coefficient ring $R=\Q[\hbar,(u_\alpha)_{\alpha\in Q_1}]$ has
one parameter $u_\alpha$ for each arrow of $Q$ and one further
parameter $\hbar$. Let $R_+$ be the ideal generated by these parameters.
The \emph{ordinary fiber} of an $R$-module $M$ is $M/R_+M$.
We assign \emph{Kac degree} $a$ to a class of cohomological degree
$-2a$. We relate this grading to polynomial degree in
Section~\ref{sec:polynomial-grading} and explain the normalization
in Remark~\ref{rem:grading}.

In this realization the variables at a vertex are the Chern roots
of its tautological bundle. For a label $\lambda$ the \emph{string
evaluation} $\Spec_\lambda$ replaces the roots at each $i\in I$ by
strings $x,x+\hbar,\ldots,x+(k-1)\hbar$, one for each part $k$ of
$\lambda_i$. The initial values $x$ are independent, and the roots
at real vertices remain free. A \emph{downset} in $\mathcal D(d)$
contains every label dominated by any of its elements. For a downset
$U$ and a label $\lambda$ we define
\[ \cF_U=\bigcap_{\mu\notin U}\ker(\Spec_\mu|_{\E_d}),\qquad \cL_\lambda=\cF_{\le\lambda}/\cF_{<\lambda}, \]
where the two downsets in the quotient consist of labels $\mu\le\lambda$
and $\mu<\lambda$, respectively. We call $\cL_\lambda$ the
\emph{layer} at $\lambda$. For instance, Example~\ref{ex:diamond}
describes the layers at two incomparable labels. We add labels of possibly different sizes
by adding the parts in corresponding positions at each vertex.

\begin{samepage}
\begin{theorem}\label{thm:main}
For every $d\ne0$ and all downsets $U,V$ we have
\[ \cF_{U\cap V}=\cF_U\cap\cF_V,\qquad \cF_{U\cup V}=\cF_U+\cF_V . \]
For $U\subseteq V$, the quotient $\cF_V/\cF_U$ is \emph{graded free}
over $R$, that is, it has a homogeneous $R$-basis.
String evaluation followed by division by the common factor
$D_\lambda$ of \eqref{eq:target} identifies $\cL_\lambda$ with the
shifted polynomial space in that formula. On ordinary fibers it induces an isomorphism
with $\cK_{\lambda,e}$ of \eqref{eq:K}. Under this isomorphism a
polynomial of degree $r$ has Kac degree $\beta_\lambda+b(G)-r$.
In particular, the character of the ordinary fiber is
$A_{Q,\lambda,e}(q)$.

The BPS Lie bracket induces a bracket on the direct sum of the layers,
taking the layers at $\lambda$ and $\mu$ to the layer at $\lambda+\mu$.
For fixed $d_I\ne0$, the direct sum over all $e$ carries an $R$-linear
action of $\g_P$ preserving the filtration. On the ordinary fibers of
the layers this action agrees, up to the signs in
Theorem~\ref{thm:lift}, with the action of Theorem~\ref{thm:action}.
More precisely, the Kac degree on the layer is the degree in
Theorem~\ref{thm:action} plus $\beta_\lambda$.
\end{theorem}
\end{samepage}

Example~\ref{ex:lift} explains why the division must precede
specialization to the ordinary fiber. The two Lie brackets use
different operations on partitions. The bracket in $\nn_Q^{\rm BB,+}$
adds multiplicities of parts, while the bracket on the BPS layers
adds parts in corresponding positions. For instance, $(2)$ and
$(1)$ give $(2,1)$ in the first grading and $(3)$ in the second. The pairing of
Theorem~\ref{thm:graph} concerns the underlying vector spaces.

\subsection*{Outline of the proofs}
We first impose the diagonal conditions without the cut bounds.
In Section~\ref{sec:diagonal} we filter the resulting spaces by
partitions at the real vertices. To describe the successive quotients,
we assign variables to the boxes of Young diagrams and lift polynomials
one column at a time. This is a form of the \emph{Gordon filtration}
used in the study of current algebras \cite[\S3.4]{AKS},
\cite[Theorem~4.1 and Appendix~A]{AK} and shuffle algebras
\cite{Gordon}. The Hilbert series of the unbounded spaces give
Hua's series before taking the logarithm.

In Section~\ref{sec:products} we prove that the direct sum of these
spaces is a symmetric algebra. To find its generators we partition
the variables into sets, translate each set independently, and
compare leading terms as we split or merge sets. This recovers the
cut bounds. The space of generators in content $\gamma$ is the
tensor product of $\cK_\gamma=\cK_{\lambda,e}$ with the polynomial
ring in a common translation coordinate. Taking the plethystic
logarithm gives \eqref{eq:mainformula}. For quivers with enough
loops the construction is closely related to Efimov's freeness
theorem \cite{Efimov} and its graph interpretation in \cite{RRT}.

Section~\ref{sec:bottom} proves \eqref{eq:mainbottom} using a rational
form of Sinha's \emph{configuration pairing} \cite[Theorem~1.8]{Sinha}.
We construct the modules of Theorem~\ref{thm:action} in
Sections~\ref{sec:framed} and~\ref{sec:action}. In
Section~\ref{sec:support} we use their simple-root strings to
determine which summands are nonzero and compute their lowest terms.

Muthiah and Weekes defined the filtration by strings on the ambient
shuffle algebra, proved its multiplicativity, and determined the
factors that arise when two strings of the same color merge
\cite[Definition~5.26, Proposition~5.28 and Lemma~5.38]{MW}.
Jindal and Negu\c{t} characterized the full BPS image by translation
bounds and wheel conditions \cite[Theorem~3.17]{JN}.
In Sections~\ref{sec:image} and~\ref{sec:filtration} we compute
the images of the partial string evaluations after division and
identify their ordinary fibers. The graph formula supplies the
equality of Hilbert series needed to compute these images over $R$.
In Section~\ref{sec:equivariant} we lift the raising and lowering
operators to equivariant BPS cohomology.

In Section~\ref{sec:consequences} we construct filtered injections
on BPS cohomology for a new arrow between distinct vertices and
for the first loop at a vertex
(Propositions~\ref{prop:filteredarrow} and~\ref{prop:firstfiltered}).
By Proposition~\ref{prop:growth}, the coefficients of
$q^{-\nu_Q(d)}A_{Q,d}(q)$ are nondecreasing in each positive
dimension at an imaginary vertex. When one such dimension $n$ varies,
the coefficient of $q^k$ is eventually a quasipolynomial in $n$ of
degree at most $k$. We express the coefficient of $n^k$ in terms of
a root multiplicity for a quiver with $k+1$ copies of the vertex.
Example~\ref{ex:period} shows that the degree and period bounds
are sharp. Section~\ref{sec:examples} illustrates the role of the
diagonal conditions in small dimensions.

\section{Marked coefficients and graph spaces}\label{sec:marked}
We associate two graded polynomial spaces to each nonzero content.
The first accounts for the coefficients of the marked Hua series.
We obtain the second by imposing cut inequalities and show that it
accounts for the logarithmic coefficients in \eqref{eq:marked}.

\subsection{Hua's series}
For partitions $\rho,\sigma$ and integers $k\ge1$, $m\ge0$, write
\[ \langle\rho,\sigma\rangle=\sum_{a,b}\min(\rho_a,\sigma_b),\qquad m_k(\rho)=\#\{a\mid\rho_a=k\},\qquad (t;t)_m=\prod_{r=1}^m(1-t^r). \]
The sum in the pairing runs over all pairs of parts, counted with
multiplicity. Fix an order on the vertices of $Q$. For a tuple
$\pi=(\lambda,\tau)$ of partitions on $I\sqcup J$, define
\[ B(\pi)=\sum_{i\in Q_0}(g_i-1)\langle\pi_i,\pi_i\rangle+\sum_{i<j}c_{ij}\langle\pi_i,\pi_j\rangle. \]
For each type $p=(i,k)$ with $i\in I$ and $k\ge1$, let
$n_p=m_k(\lambda_i)$. We mark each of these $n_p$ parts by the same
variable $z_p$. At a real vertex $j$ we record only $e_j=|\tau_j|$.
Write $n=(n_p)_p$. The content $\gamma=(n,e)$ determines a monomial
$Z^\gamma$ and a dimension vector $d=\dvec(\gamma)$ by
\[ Z^\gamma=\prod_p z_p^{n_p}\prod_{j\in J}X_j^{e_j},\qquad d_i=\sum_{k\ge1} k n_{i,k}\ (i\in I),\qquad d_j=e_j\ (j\in J). \]
Here $Z$ denotes the family of variables $z_p$ and $X_j$.
We work with formal series over $\Q(q)$ and assign $Z^\gamma$
degree $|d|=\sum_i d_i$. Only finitely many monomials occur in
each degree.

For $r\ge1$, the \emph{Adams operation} $\psi_r$ raises $q$ and
each variable in $Z$ to the $r$th power. For series $F$ and $f$
with constant terms $1$ and $0$, respectively, the plethystic
logarithm and its inverse, the \emph{plethystic exponential}, are
\[ \Log F=\sum_{r\ge1}\frac{\mu(r)}r\log(\psi_r F),\qquad \Exp f=\exp\left(\sum_{r\ge1}\frac{\psi_r(f)}r\right), \]
where $\mu$ is the M\"obius function. We write $[Z^\gamma]$ for
coefficient extraction. With $\lambda$ determined by $n$, we define
the \emph{marked series} $\sU$ and its logarithmic coefficients by
\begin{align}
 \sU(Z;q)&=\sum_\gamma \sU_\gamma(q)Z^\gamma,\qquad
 \sU_\gamma(q)=
 \sum_{\substack{\tau_j\vdash e_j\\j\in J}}
 \frac{q^{B(\lambda,\tau)}}{\displaystyle\prod_p(q^{-1};q^{-1})_{n_p}
 \prod_{j\in J,k\ge1}(q^{-1};q^{-1})_{m_k(\tau_j)}},
 \label{eq:source}\\
 A_\gamma(q)&=A_{Q,\lambda,e}(q)
       =(q-1)[Z^\gamma]\Log \sU(Z;q)\qquad(\gamma\ne0).
 \label{eq:marked}
\end{align}
Introduce a variable $X_i$ at each imaginary vertex $i$.
The substitution $z_{i,k}\mapsto X_i^k$ recovers Hua's series
and commutes with the Adams operations. Thus Hua's formula
\cite[Theorems~4.6 and~4.9]{HuaCount} gives
\begin{equation}\label{eq:collapse}
 \sum_{\dvec(\gamma)=d} A_\gamma(q)=A_{Q,d}(q)\qquad(d\ne0).
\end{equation}
Equivalently, we may start with Hua's refined Kac functions
\cite[Definition~2.1 of the preprint]{Hua}, in which the parts at
every vertex are marked and $X_{ik}^k$ plays the role of $z_{i,k}$.
Making the substitution only at the real vertices sums those
functions over all tuples $\tau$ with $|\tau_j|=e_j$ and gives
\eqref{eq:marked}.

\subsection{The occurrence graph}
The occurrence graph $G_\gamma$ of a content $\gamma$ has
$n_p$ core vertices of each type $p=(i,k)$ and $e_j$ vertices of
each type $j\in J$. A core vertex $v$ of type $(i,k)$ has color
$i(v)=i$, length $k_v=k$ and variable $x_v$. The vertices of type
$j\in J$ have color $j$ and length one. We call their variables
$y_{j,1},\ldots,y_{j,e_j}$ the \emph{roots at $j$}, since in
Section~\ref{sec:image} they will be the Chern roots at that vertex.
The graph has no loops. The edge multiplicity between distinct
occurrences of lengths $a,b$ and colors $i,j$ is
\[
\begin{cases}
 c_{ij}\min(a,b)&\text{if }i\ne j,\\
 2(g_i-1)\min(a,b)&\text{if }i=j\in I,\\
 0&\text{if }i=j\in J.
 \end{cases}
\]
Write $\mathfrak S_m$ for the symmetric group on $m$ letters.
The group $H_\gamma=\prod_p\mathfrak S_{n_p}\times\prod_{j\in J}\mathfrak S_{e_j}$
acts by permuting the occurrences of each type.

Let $V_\gamma$ and $M_\gamma$ be the numbers of vertices and edges
of $G_\gamma$. We will use the shift
\begin{equation}\label{eq:L}
 L_\gamma=M_\gamma+\sum_{i\in I}(g_i-1)d_i-\sum_{j\in J}e_j,
 \qquad L_\gamma+1=\beta_\lambda+M_\gamma-V_\gamma+1 .
\end{equation}
The second identity follows from
$V_\gamma=\sum_{i\in I}\ell(\lambda_i)+\sum_{j\in J}e_j$.
If we partition the occurrences into sets of contents $\gamma_s$,
the induced graph on each set is $G_{\gamma_s}$ up to relabeling.
Thus $L_\gamma-\sum_s L_{\gamma_s}$ counts the edges between
different sets. We will use this identity to grade the product
in Section~\ref{sec:products}.

\subsection{Graph cuts}
Let $G$ be a finite loopless multigraph with at least one vertex,
and attach a variable $\xi_v$ to each vertex $v$. For a nonempty
proper subset $S$ of the vertices, the \emph{cut} $\partial S$
consists of the edges joining $S$ to its complement, with parallel
edges counted separately. For a polynomial $f$ in the $\xi_v$,
write $\deg_S f$ for its degree in $u$ after adding $u$ to
every $\xi_v$ with $v\in S$. We set $\deg_S 0=-\infty$.

Choose an orientation of each edge $a$, and let $\ell_a=\xi_w-\xi_v$
if $a$ points from $v$ to $w$. The central zonotopal space of $G$ is
\[ \Psp(G)=\operatorname{span}_{\Q}\left\{\prod_{a\in D}\ell_a\ \middle|\ D\subseteq E(G),\ G\setminus D\text{ is connected}\right\}. \]
This space is independent of the orientations. A single vertex gives
$\Psp(G)=\Q$, and a disconnected graph gives $\Psp(G)=0$. We give
a direct proof of the characterization by cuts
\cite[\S3]{HR}, \cite[\S2]{RRT} and derive a degree bound for
independent translations.

\begin{lemma}\label{lem:cut}
A polynomial $f$ belongs to $\Psp(G)$ if and only if it is invariant
under simultaneous translation of all variables and
$\deg_S f<|\partial S|$ for every nonempty proper subset $S$ of the
vertices. More generally, let $\mathcal C$ be a set partition of
the vertices into $s$ blocks, and let $M(\mathcal C)$ count the edges
between distinct blocks. Write $C(v)$ for the block containing $v$
and $\mathbf u=(u_C)_{C\in\mathcal C}$ for independent variables.
Every $f\in\Psp(G)$ satisfies
\begin{equation}\label{eq:blockcut}
 \deg_{\mathbf u} f\big((\xi_v+u_{C(v)})_v\big)
       \le M(\mathcal C)-s+1,
\end{equation}
where the degree is total in the $u_C$.
\end{lemma}
\begin{proof}
Every product $\prod_{a\in D}\ell_a$ in the definition of $\Psp(G)$
is translation invariant. After the indicated translations, its
degree in $\mathbf u$ counts the edges of $D$ between distinct
blocks. At least $s-1$ of the $M(\mathcal C)$ edges lie outside
$D$, since $G\setminus D$ is connected. This proves \eqref{eq:blockcut},
which gives the cut inequalities when $s=2$.

For the converse we induct on the number of edges. An empty cut
forces $f=0$. For a single vertex, translation invariance forces
$f$ to be constant. Otherwise choose an edge $a=vw$, contract it
and discard any loops created by the contraction. Each cut of
$G/a$ comes from a cut of $G$ with $v,w$ on the same side. Thus
the restriction of $f$ to $\xi_v=\xi_w$ satisfies the same hypotheses
for $G/a$. By induction it is a linear combination of the products
defining $\Psp(G/a)$.

Lift each product using the corresponding oriented edges of $G$.
Their complement contains $a$ and is connected after contracting
$a$, so it is connected in $G$. Hence the resulting linear
combination belongs to $\Psp(G)$. Its difference from $f$ vanishes
on $\xi_v=\xi_w$ and has the form $\ell_a h$ with $h$ translation
invariant.
For a cut separating $v$ and $w$, division by $\ell_a$ lowers the
degree in the translation parameter by one. For all other cuts the
degree is unchanged. Hence $h$ satisfies the cut inequalities for
$G\setminus a$. By induction $h\in\Psp(G\setminus a)$, so
$\ell_a h\in\Psp(G)$ as required.
\end{proof}

\subsection{Diagonals at the real vertices}
For each $j\in J$, choose a partition $\tau_j\vdash e_j$ and divide
the roots at $j$ into groups of sizes $r_{j,a}=\tau_{j,a}$. The
\emph{diagonal evaluation} $\Delta_\tau$ sets all roots in the $a$th
group at $j$ equal to a new variable $Y_{j,a}$. On $H_\gamma$-invariants
the result is independent of the choice of groups. Writing
$(r)_+=\max(r,0)$, we define
\begin{align}
 P_\tau={}&
 \prod_{\substack{v\ {\rm core}\\j\in J,\ a}}
 (Y_{j,a}-x_v)^{c_{i(v)j}(r_{j,a}-k_v)_+}
  \label{eq:wheel0}\\*
 &{}\cdot\prod_{\substack{j<j'\ {\rm in}\ J\\a,b}}
 (Y_{j',b}-Y_{j,a})^{c_{jj'}
 (r_{j,a}r_{j',b}-\min(r_{j,a},r_{j',b}))}.\nonumber
\end{align}
When every group has size one, $P_\tau=1$. Write $x=(x_v)_v$ and
$y=(y_{j,a})_{j,a}$ for the two families of variables. We give them
all degree one and define
\begin{align}
 \cW_\gamma&=\{f\in\Q[x,y]^{H_\gamma}\colon
             P_\tau\mid\Delta_\tau f\text{ for every }\tau\},
 \label{eq:W}\\
 \cK_\gamma&=\cW_\gamma\cap\Psp(G_\gamma)
       \qquad(\gamma\ne0),\qquad \cW_0=\Q .
 \label{eq:K}
\end{align}
We call the divisibilities in \eqref{eq:W} the \emph{wheel conditions}.
We can check each power of a linear factor separately, leaving
all roots outside the group or pair of groups in question free.
Indeed, further specialization preserves each divisibility, and
the distinct linear factors in \eqref{eq:wheel0} are pairwise
relatively prime.

We also write $\cK_{\lambda,e}$ for $\cK_\gamma$ when $\gamma\ne0$.
We denote the Hilbert series by
\[ W_\gamma(t)=\Hilb(\cW_\gamma;t),\qquad K_\gamma(t)=\Hilb(\cK_\gamma;t)\quad(\gamma\ne0). \]

\subsection{Framing partitions}\label{sec:generaldata}
The comparison in Proposition~\ref{prop:framedcomparison} calls for
a generalization of the edges and diagonal conditions between the
core and the real vertices. For $p=(i,k)$ and $j\in J$, first write
$\sigma_{pj}=(k^{c_{ij}})$. Each core vertex of type $p$ is joined
to each occurrence at $j$ by $\ell(\sigma_{pj})$ edges. For a
group of size $b$ at $j$, the corresponding exponent in
\eqref{eq:wheel0} is
\begin{equation}\label{eq:orders}
 h_{pj}(b)=\sum_{r\in\sigma_{pj}}(b-r)_+
          =b\,\ell(\sigma_{pj})-\langle(b),\sigma_{pj}\rangle ,
\end{equation}
where the sum counts parts with multiplicity. We set $h_{pj}(0)=0$.

We now allow arbitrary \emph{framing partitions} $\sigma_{pj}$,
including the empty partition. We still use $\ell(\sigma_{pj})$
for the edge multiplicity and $h_{pj}(b)$ for the exponent, so
$G_\gamma$, $M_\gamma$, $L_\gamma$ and $P_\tau$ all depend on the
framing partitions. In $B(\lambda,\tau)$ we replace the terms
involving both $I$ and $J$ by $\sum_{p,j}n_p\langle\sigma_{pj},\tau_j\rangle$.
We use this exponent in \eqref{eq:source} and define $A_\gamma$
as in \eqref{eq:marked}. We apply \eqref{eq:collapse} only for the
original partitions $\sigma_{pj}=(k^{c_{ij}})$.

The following theorem computes the two Hilbert series. We prove
the first identity in Section~\ref{sec:diagonal} and the second in
Section~\ref{sec:products}.

\begin{theorem}\label{thm:char}
For arbitrary framing partitions and every content $\gamma$ we have
\begin{equation}\label{eq:gordon}
 W_\gamma(t)=t^{L_\gamma}\sU_\gamma(t^{-1}).
\end{equation}
For every nonzero $\gamma$ we have
\begin{equation}\label{eq:character}
 A_\gamma(q)=q^{L_\gamma+1}K_\gamma(q^{-1}).
\end{equation}
\end{theorem}

For instance, if $\gamma$ consists of a single occurrence at $j\in J$,
then $L_\gamma=-1$ and $\cK_\gamma=\Q$, so \eqref{eq:character} gives
$A_\gamma(q)=1$. For two occurrences at $j$ and no others the graph
is disconnected, so $A_\gamma(q)=0$.

The wheel conditions can force vanishing even for a connected graph.
Take a quiver with two real vertices joined by one arrow, and let
$d=(2,1)$. The occurrence graph is a tree, so the central zonotopal
space consists of constants. When the two roots at the first vertex
coincide at $Y$, the wheel condition requires divisibility by $Y-z$,
where $z$ is the root at the second vertex. Thus $\cK_\gamma=0$.

\section{Diagonal evaluation and Hua's series}\label{sec:diagonal}
To prove \eqref{eq:gordon} we adapt the Gordon filtration for
current algebras \cite[\S3.4]{AKS}, \cite[Theorem~4.1 and Appendix~A]{AK}.
We filter $\cW_\gamma$ by successive intersections of kernels of
diagonal evaluations at the real vertices. The first step is to
bound the order of vanishing when two groups at the same vertex
coincide \cite[Lemma~A.1]{AK}.

\begin{lemma}\label{lem:confluent}
Let $a\ge b>0$ be integers and let $f$ be a symmetric polynomial in
$a+b$ variables with coefficients in a polynomial ring over $\Q$.
Suppose that evaluating $f$ at $a+b-p$ copies of $x$ and $p$ copies
of $y$ gives zero for $0\le p<b$ and for $a<p\le a+b$. Then the
value at $a$ copies of $x$ and $b$ copies of $y$ is divisible by
$(y-x)^{2b}$.
\end{lemma}
\begin{proof}
Expand $f(x+z_1,\ldots,x+z_{a+b})$, set $p$ of the $z_i$ equal to
$u$ and set the rest equal to zero. The coefficient of $u^r$ is a
polynomial in $p$ of degree at most $r$. Indeed, by symmetry the
monomials of degree $r$ involving exactly $s$ variables contribute
a fixed multiple of $\binom{p}{s}$, with $s\le r$. For $r<2b$ the
$2b$ distinct values of $p$ in the hypothesis force this coefficient
to vanish identically. Taking $p=b$ and $u=y-x$ proves the claim.
\end{proof}

\subsection{The image of a diagonal evaluation}
Choose a total order on the tuples $\tau=(\tau_j)_{j\in J}$ with
$\tau_j\vdash e_j$ such that $\rho$ precedes $\tau$ whenever
$\rho>\tau$ in componentwise dominance order. Let $U_\tau$ consist
of the elements of $\cW_\gamma$ killed by all evaluations preceding
$\Delta_\tau$. These subspaces form a decreasing filtration.

Write $Y=(Y_{j,a})_{j,a}$. Let $H_\tau$ be the group that permutes
the $x_v$ of each core type and, for each $j$, the $Y_{j,a}$ with
the same part size $\tau_{j,a}$. Define
\[ D_\tau^0=\prod_{j\in J}\prod_{u<v}(Y_{j,v}-Y_{j,u})^{2\min(\tau_{j,u},\tau_{j,v})}. \]

\begin{proposition}\label{prop:gordon}
The image of $U_\tau$ is
\[ \Delta_\tau U_\tau=P_\tau D_\tau^0\cdot\Q[x,Y]^{H_\tau}. \]
Every polynomial on the right has a preimage in $\cW_\gamma$
that vanishes under $\Delta_\rho$ whenever $\rho\not\le\tau$.
\end{proposition}
\begin{proof}
Let $f\in U_\tau$. Choose two groups at $j$ of sizes $a\ge b$
and evaluate all other groups as prescribed by $\tau$. For
$0\le p<b$ or $a<p\le a+b$, replacing $(a,b)$ by $(a+b-p,p)$,
omitting any zero part and reordering gives a partition strictly
dominating $\tau_j$. The resulting evaluation of $f$ is therefore
zero. Lemma~\ref{lem:confluent} gives the factor of $D_\tau^0$ for
this pair. The factors for distinct pairs are relatively prime,
and every linear factor of $P_\tau$ involves two different colors.
Thus the wheel conditions give $P_\tau D_\tau^0\mid\Delta_\tau f$.
Both polynomials are $H_\tau$-invariant, so their quotient is too.

For the reverse inclusion we construct a preimage by assigning the
roots at each $j$ bijectively to the boxes of the Young diagram
of $\tau_j$. For a box $v$, write $s(v)$ for its column number,
starting at one on the left, and $y_v$ for its root. For this
assignment let $F_\tau$ be the product of the following factors.
\begin{enumerate}
\item For each column of each diagram, take the square of the
Vandermonde determinant in the roots of the column.
\item For each core vertex $u$ of type $p$, each $j\in J$ and each
part $k$ of $\sigma_{pj}$, take $y_v-x_u$ for every box $v$ of
$\tau_j$ in a column $s(v)>k$.
\item For each $j<j'$ in $J$, take $(y_w-y_v)^{c_{jj'}}$ for every
pair of boxes $v$ of $\tau_j$ and $w$ of $\tau_{j'}$ with $s(v)\ne s(w)$.
\end{enumerate}

Choose any grouping of the roots for $\Delta_\rho$ and suppose
$\Delta_\rho F_\tau\ne0$.
By the first rule, the roots in each group occupy distinct columns.
A group of size $b$ thus occupies at most $k$ boxes in the first
$k$ columns. Each part $k$ in the second rule contributes at least
$(b-k)_+$ powers of the required difference. Two groups of sizes
$a,b$ at different real vertices have at most $\min(a,b)$ column
numbers in common. The third rule therefore contributes at least
$ab-\min(a,b)$ powers per arrow. This proves
$P_\rho\mid\Delta_\rho F_\tau$ for every assignment of the roots.

At any $j$, the largest $r$ groups occupy at most $r$ boxes in
each column. Since column $s$ has height $\tau'_{j,s}$, we obtain
\[ \sum_{a=1}^r \rho_{j,a}\le\sum_{s\ge1}\min(r,\tau'_{j,s})=\sum_{a=1}^r\tau_{j,a}. \]
Thus $\rho\le\tau$. For $\rho=\tau$, the bound in every column must
be attained for each $r$. Subtracting the counts for $r-1$ from those
for $r$, we see that the $r$th group occupies exactly the columns
$1,\ldots,\tau_{j,r}$. Hence two groups at $j$ share as many columns
as the size of the smaller group. The squared Vandermonde determinants
give $D_\tau^0$, and the other two rules give $P_\tau$ with the
prescribed signs. Consequently every assignment with
$\Delta_\tau F_\tau\ne0$ gives the same product $P_\tau D_\tau^0$.

We next lift any $h\in\Q[x,Y]^{H_\tau}$. For $m,b\ge1$, take the
difference of the sums of $m$th powers in columns $b$ and $b+1$.
For each assignment with $\Delta_\tau F_\tau\ne0$, we have
\[ \Delta_\tau\left(\sum_{\substack{v\in\tau_j\\s(v)=b}}y_v^m-\sum_{\substack{v\in\tau_j\\s(v)=b+1}}y_v^m\right)=\sum_{a:\tau_{j,a}=b}Y_{j,a}^m. \]
Indeed, a group contributes to the difference exactly when it has
size $b$ (Figure~\ref{fig:columns}). Over $\Q$ these power sums
and the invariant polynomials in the core variables generate
$\Q[x,Y]^{H_\tau}$. Replacing the power sums in an expression for
$h$ by the corresponding column differences gives a lift
$\widetilde h\in\Q[x,y]$ invariant under permutations of core
vertices of equal type.

Sum $F_\tau\widetilde h$ over all permutations of the roots at
each $j$. By the preceding divisibilities, the sum belongs to
$\cW_\gamma$, and it vanishes under $\Delta_\rho$ for every
$\rho\not\le\tau$. Under $\Delta_\tau$, each summand with
$\Delta_\tau F_\tau\ne0$ gives $P_\tau D_\tau^0 h$.
There are $\big(\prod_{j,s}\tau'_{j,s}!\big)\big(\prod_{j,a}\tau_{j,a}!\big)$
such assignments. Indeed, we first arrange the prescribed groups
within each column and then distribute the distinct roots of each
group among its boxes. Dividing the sum by this number gives the
required preimage.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.93cm,y=.79cm,
  box/.style={draw=black!70,minimum width=.93cm,minimum height=.79cm,
               inner sep=0pt,font=\small}]
\foreach \r/\n/\letter in {1/3/a,2/2/b,3/2/c}{
 \foreach \s in {1,...,\n}{
  \node[box,fill=blue!7] at (\s,-\r) {$\letter_{\s}$};
  \node[box,fill=blue!7] at (6.6+\s,-\r) {$Y_{\r}$};
 }}
\foreach \s in {1,2,3} {
 \node[font=\scriptsize] at (\s,-.18) {col.\ \s};
 \node[font=\scriptsize] at (6.6+\s,-.18) {col.\ \s};
}
\draw[->,thick] (4,-2) -- node[above] {$\Delta_{(3,2,2)}$} (6.5,-2);
\end{tikzpicture}
\caption{An assignment of roots to the boxes of $(3,2,2)$.
After evaluation, the difference of the sums of $m$th powers in
the second and third columns is $Y_2^m+Y_3^m$. For a core vertex
with variable $x$, a framing part of size two contributes the
factor $Y_1-x$.}\label{fig:columns}
\end{figure}

\begin{proof}[Proof of \eqref{eq:gordon}]
The kernel of $\Delta_\tau$ on $U_\tau$ is the next subspace in
the filtration. The last evaluation, for which all groups have
size one, is injective. Thus $W_\gamma(t)$ is the sum of the
Hilbert series of the images in Proposition~\ref{prop:gordon}.

To compute the degree of $P_\tau D_\tau^0$, let $E_I$ be the sum
of the terms of $B(\lambda,\tau)$ involving only imaginary vertices.
In each pairing $\langle\lambda_i,\lambda_i\rangle$ the terms
pairing a part with itself sum to $d_i$. The remaining terms of
$E_I$ count the edges within the core. Thus, if $M_J$ counts the
edges with at least one occurrence at a real vertex, \eqref{eq:L}
gives $L_\gamma=E_I+M_J-\sum_{j\in J}e_j$.

For a core vertex of type $p$ and a group of size $b$ at $j$,
subtract the corresponding term of $B$ from the number of edges
between them. By \eqref{eq:orders} the difference is $h_{pj}(b)$.
For groups of sizes $a,b$ at distinct real vertices, the difference
is $ab-\min(a,b)$ per arrow. These differences sum to $\deg P_\tau$.
Since $\deg D_\tau^0=\sum_{j\in J}(\langle\tau_j,\tau_j\rangle-e_j)$,
we obtain $\deg(P_\tau D_\tau^0)=L_\gamma-B(\lambda,\tau)$.

The elementary symmetric functions in each set of permuted variables
freely generate the ring $\Q[x,Y]^{H_\tau}$. We thus obtain
\[ \Hilb(\Delta_\tau U_\tau;t)=\frac{t^{L_\gamma-B(\lambda,\tau)}}{\displaystyle\prod_p(t;t)_{n_p}\prod_{j\in J,k\ge1}(t;t)_{m_k(\tau_j)}}. \]
Summing over $\tau$ gives \eqref{eq:gordon} by \eqref{eq:source}.
\end{proof}

\section{Independent translations and the logarithm}\label{sec:products}
To prove \eqref{eq:character}, we give $\bigoplus_\gamma\cW_\gamma$
a commutative product. We show that a space of free generators is
obtained by multiplying the elements of each $\cK_\gamma$ by powers
of a common translation coordinate. If $J=\varnothing$, each
$\cW_\gamma$ is the full ring of invariant polynomials. In this
case compare Efimov's freeness theorem \cite[\S3]{Efimov} and the
description of the generators in \cite[\S4]{RRT}. We continue to
allow arbitrary framing partitions.

\subsection{The product over set partitions}
Fix a total order on the types, including the types $j\in J$.
Orient every edge between distinct types from the smaller to the
larger type. Between two occurrences of the same type, orient all
parallel edges in the same direction. Their multiplicity is even,
so reversing this direction has no effect on the product of the
corresponding differences.

Write $\xi_v$ for the variable at an occurrence $v$ and
$\xi_B=(\xi_v)_{v\in B}$ for the variables on a set $B$ of
occurrences. For disjoint sets $B,C$, let $D(B,C)$ be the product
of the oriented differences $\ell_a$ over all edges joining $B$
and $C$. Thus $D(B,C)=D(C,B)$. Given nonzero contents
$\gamma_1,\ldots,\gamma_s$ with sum $\gamma$ and polynomials
$f_i\in\cW_{\gamma_i}$, define
\begin{equation}\label{eq:block}
 f_1*\cdots*f_s=
 \sum_{(B_1,\ldots,B_s)}
   \left(\prod_i f_i(\xi_{B_i})\right)
   \prod_{i<j}D(B_i,B_j).
\end{equation}
Here we sum over ordered set partitions of the occurrences of
$G_\gamma$ in which $B_i$ has content $\gamma_i$. We evaluate $f_i$
on $\xi_{B_i}$ by matching variables of the same type. The result is
independent of the choice of matching by $H_{\gamma_i}$-invariance.
Elements of $\cW_0=\Q$ act by scalar multiplication.

\begin{lemma}\label{lem:product}
The product \eqref{eq:block} takes values in $\cW_\gamma$ and makes
$\bigoplus_\gamma\cW_\gamma$ a commutative associative algebra with
unit $1\in\cW_0$. The product is graded if we assign degree
$\deg f-L_\gamma$ to each homogeneous $f\in\cW_\gamma$.
\end{lemma}
\begin{proof}
A permutation of occurrences of the same type permutes the
summands without changing their signs. To check the wheel conditions,
apply $\Delta_\tau$ to one summand. Suppose a group of size $b$ at
$j$ has $b_i$ roots in $B_i$. For a core vertex of type $p$ in
$B_i$, the edges to the roots outside $B_i$ and the wheel condition
on $f_i$ together give at least
\[ (b-b_i)\ell(\sigma_{pj})+h_{pj}(b_i)\ \ge\ h_{pj}(b) \]
powers of the required difference. By \eqref{eq:orders} this
inequality follows from $\min(b_i,k)\le\min(b,k)$ for each part
$k$ of $\sigma_{pj}$.

Now consider groups of sizes $a,b$ at two distinct real vertices.
Let $a_i,b_i$ count their respective roots in $B_i$. The edges
between different sets $B_i$ and the wheel conditions on the $f_i$
together give an exponent per arrow of at least
\[ ab-\sum_i a_i b_i+\sum_i\big(a_i b_i-\min(a_i,b_i)\big)=ab-\sum_i\min(a_i,b_i)\ \ge\ ab-\min(a,b). \]
Thus $P_\tau$ divides each evaluated summand.

Symmetry of $D(B,C)$ gives commutativity. In any parenthesization
of the product, each ordered partition occurs once and each edge
between different sets $B_i$ contributes exactly one difference.
This proves associativity. By \eqref{eq:L}, these differences have
total degree $L_\gamma-\sum_i L_{\gamma_i}$, which proves the
grading assertion.
\end{proof}

For $\gamma\ne0$ we use the mean $c_\gamma=V_\gamma^{-1}\sum_v\xi_v$
as a \emph{translation coordinate}. Ordinary polynomial multiplication
embeds $\cK_\gamma\otimes\Q[c_\gamma]$ in $\cW_\gamma$. Indeed,
multiplication by $c_\gamma$ preserves the wheel conditions.
If $\sum_{a=0}^m f_a c_\gamma^a=0$ with $f_a\in\cK_\gamma$, then
simultaneous translation by $u$ leaves each $f_a$ fixed and sends
$c_\gamma$ to $c_\gamma+u$. Comparing coefficients of $u^m$ gives
$f_m=0$, and the remaining coefficients vanish in turn.

We give $c_\gamma$ polynomial degree one. For a graded space $V$,
let $V\sh{a}$ denote $V$ with all degrees increased by $a$, and let
$\sym(V)$ be its ordinary symmetric algebra over $\Q$.

\begin{theorem}\label{thm:free}
The product $*$ induces the following isomorphism of algebras,
graded by content and by the shifted degree of Lemma~\ref{lem:product}.
\begin{equation}\label{eq:sym}
 \sym\left(\bigoplus_{\gamma\ne0}
     (\cK_\gamma\otimes\Q[c_\gamma])\sh{-L_\gamma}\right)
 \ \xrightarrow{\ \sim\ }\
 \bigoplus_\gamma\cW_\gamma\sh{-L_\gamma}.
\end{equation}
\end{theorem}

\subsection{Leading terms of products}
Fix a nonzero content $\gamma$ and a set partition
$\mathcal C=\{C_1,\ldots,C_s\}$ of its occurrences. We translate
the variables on $C_j$ by $u_j$ independently for each $j$.
Writing $u=(u_1,\ldots,u_s)$ and $u_{C(v)}=u_j$ if $v\in C_j$, define
\[ f_{\mathcal C}(\xi,u)=f\big((\xi_v+u_{C(v)})_v\big),\qquad d_{\mathcal C}(f)=\deg_u f_{\mathcal C},\qquad a_{\mathcal C}(f)=d_{\mathcal C}(f)-M(\mathcal C). \]
Here $\deg_u$ is the total degree in the translation variables.
After translation, the highest homogeneous component of the
product of the edge differences between distinct blocks is
\[ \delta_{\mathcal C}(u)=\prod_{\substack{v\to w\\ C(v)\ne C(w)}}(u_{C(w)}-u_{C(v)}), \]
a polynomial of degree $M(\mathcal C)$ with one factor for each
oriented edge between distinct blocks.

\begin{lemma}\label{lem:tests}
For $1\le i\le r$, let $\gamma_i\ne0$, $f_i\in\cK_{\gamma_i}$ and
$a_i\in\N$. Suppose $\sum_i\gamma_i=\gamma$ and write $A=\sum_i a_i$.
After translation by $u$, the $*$-product of the $f_i c_{\gamma_i}^{a_i}$
has degree at most $M(\mathcal C)+A$ in $u$. Equality requires
$r\ge s$. If $r=s$, the component of $u$-degree $M(\mathcal C)+A$ is
\begin{equation}\label{eq:topsymbol}
 \delta_{\mathcal C}(u)
 \sum_{\pi}\prod_{j=1}^s f_{\pi(j)}(\xi_{C_j})\,u_j^{a_{\pi(j)}},
\end{equation}
where the sum runs over permutations $\pi$ for which $C_j$ has
content $\gamma_{\pi(j)}$ for all $j$.
\end{lemma}
\begin{proof}
Consider a summand of \eqref{eq:block} indexed by $B_1,\ldots,B_r$.
Let $h_i$ count the nonempty intersections $B_i\cap C_j$ as $j$
varies, and let $m_i$ count the edges of the induced graph on $B_i$
joining distinct intersections. By \eqref{eq:blockcut} the translate
of $f_i$ has $u$-degree at most $m_i-h_i+1$. The factors
$D(B_i,B_{i'})$ together have $u$-degree $M(\mathcal C)-\sum_i m_i$.
Since $c_{\gamma_i}^{a_i}$ contributes at most $a_i$, the degree
of the summand is at most $M(\mathcal C)+A-\sum_i(h_i-1)$.

Thus a summand of degree $M(\mathcal C)+A$ requires $h_i=1$ for
all $i$. In other words, the partition into the $B_i$ refines
$\mathcal C$, so $r\ge s$. If $r=s$, the partitions agree up to
permutation. On $B_i=C_j$ the translation fixes $f_i$ and adds
$u_j$ to the mean. The leading term of the edge factors is
$\delta_{\mathcal C}(u)$, which gives \eqref{eq:topsymbol}.
\end{proof}

\begin{proof}[Injectivity in Theorem~\ref{thm:free}]
Choose a homogeneous basis of each $\cK_\gamma$. The products
$f c_\gamma^a$ with $f$ a basis element and $a\in\N$ form a basis
of the generating space on the left of \eqref{eq:sym}. Suppose that
the images of distinct monomials in these generators satisfy a
nontrivial linear relation. We may assume that the monomials have
the same nonzero content. Among those with nonzero coefficients,
choose one maximizing first the sum $A$ of the exponents of the
translation coordinates and then the number $s$ of factors.

Choose $\mathcal C$ so that the contents of its blocks are those
of the chosen factors. By Lemma~\ref{lem:tests}, a monomial can
contribute to the component of $u$-degree $M(\mathcal C)+A$ only
if it has the same $A$ and the same multiset of contents.
Divide this component by $\delta_{\mathcal C}(u)$. Each term
in the resulting sums in \eqref{eq:topsymbol} is a product of
basis elements in disjoint sets of variables times a monomial
in $u$. These terms belong to a tensor product basis. Distinct
monomials in the generators give disjoint subsets of this basis,
and repeated factors contribute positive integer multiplicities.
Thus the sums are linearly independent, contradicting the relation.
\end{proof}

\subsection{Refining and coarsening a set partition}
For surjectivity, we show how to cancel the leading terms of a
polynomial by subtracting a linear combination of products of
generators. Take a nonzero homogeneous $f\in\cW_\gamma$ and choose
a set partition $\mathcal C$ of the occurrences maximizing the pair
\begin{equation}\label{eq:maxpair}
 (A,s)=\big(a_{\mathcal C}(f),\,|\mathcal C|\big)
 \qquad\text{in lexicographic order}.
\end{equation}
The partition with a single block shows that $A\ge0$. Let
$D=d_{\mathcal C}(f)=M(\mathcal C)+A$ and write $H(\xi,u)$ for
the component of $u$-degree $D$ in $f_{\mathcal C}$.

\begin{lemma}\label{lem:recover}
If $C_j$ has content $\gamma_j$, then
\begin{equation}\label{eq:tensor}
 H=\delta_{\mathcal C}(u)\,F,\qquad
 F\in\left(\bigotimes_{j=1}^s\cK_{\gamma_j}\right)
       \otimes\Q[u_1,\ldots,u_s]_A ,
\end{equation}
where the subscript $A$ denotes the homogeneous component of
degree $A$. Permuting the $C_j$ of equal content, together with
their variables and the corresponding $u_j$, leaves $F$ fixed.
\end{lemma}
\begin{proof}
For each pair $i\ne j$, merge $C_i$ and $C_j$. If $m$ edges join them,
then the new partition has $M(\mathcal C)-m$ edges between distinct
blocks. Substitute $u_i=u_j+v$ and compute the degree in the
remaining $s-1$ translation variables, treating $v$ as a coefficient.
This amounts to adding $v$ to the original variables in $C_i$
and then translating according to the coarser partition. By
maximality of $A$, the degree is at most $M(\mathcal C)-m+A=D-m$.

After this substitution, the coefficient of $v^h$ in $H$ is
homogeneous of degree $D-h$ in the remaining translation variables.
It cannot cancel against a term of lower original $u$-degree.
Hence it vanishes for $h<m$, so $(u_i-u_j)^m$ divides $H$.
As the linear factors for different pairs are relatively prime,
$\delta_{\mathcal C}(u)$ divides $H$. The quotient $F$ is homogeneous
of $u$-degree $A$.

Translating all the original variables in $C_j$ by a constant
amounts to adding that constant to $u_j$. This leaves the highest
homogeneous component $H$ unchanged. To obtain the cut inequalities
within $C_j$, split it into nonempty sets $S$ and $C_j\setminus S$
and add a new variable $v$ to the variables in $S$. If $m$ edges
join the two sets, the finer partition has $M(\mathcal C)+m$ edges
between distinct blocks. The two new translation parameters
$u_j+v$ and $u_j$ are obtained from $u_j,v$ by an invertible linear
change of variables. Since the finer partition has $s+1$ blocks,
maximality in \eqref{eq:maxpair} forces its first coordinate to be
at most $A-1$. Thus the total degree in $(u,v)$ is at most $D+m-1$.

The component of $u$-degree $D$ is the translate of $H$ on $S$.
It therefore has $v$-degree at most $m-1$. Dividing by
$\delta_{\mathcal C}(u)$ preserves this bound and translation
invariance. Hence $F$ satisfies the hypotheses of Lemma~\ref{lem:cut}
in the variables of each $C_j$.

To check the wheel conditions, evaluate a diagonal within one
$C_j$ and leave all other roots free. Translation of $C_j$ preserves
each difference required within this set. Thus the prescribed powers
divide the specialized $f_{\mathcal C}$ coefficient by coefficient
in $u$. In particular, they divide the specialization of $H$.
Since they are relatively prime to $\delta_{\mathcal C}(u)$, they
also divide the specialization of $F$.

Within each $C_j$, invariance under permutations of occurrences
of the same type follows from that of $f$. On expanding $F$ in a
basis of polynomials in the other variables, we see that each
coefficient belongs to $\cK_{\gamma_j}$. Applying this argument
successively to all $j$ gives \eqref{eq:tensor}.

Finally, a permutation of the $C_j$ of equal content lifts to an
element of $H_\gamma$ by matching occurrences of each type. If we
also permute the $u_j$ accordingly, we fix $H$ and, by the orientation
convention in \eqref{eq:block}, $\delta_{\mathcal C}(u)$. Thus the
permutation fixes $F$.
\end{proof}

\begin{proof}[Surjectivity in Theorem~\ref{thm:free}]
Choose a homogeneous basis for each $\cK_{\gamma_j}$, using the
same basis for equal contents. Expand $F$ in these bases and in
monomials in $u$. By Lemma~\ref{lem:recover}, $F$ is a linear
combination of orbit sums of basis elements
$\prod_j f_j(\xi_{C_j})u_j^{a_j}$ under permutations of the $C_j$
of equal content. Here $\sum_j a_j=A$ and
$\sum_j\deg f_j=\deg f-D$ by homogeneity.

Translate the $*$-product of the $f_j c_{\gamma_j}^{a_j}$ according
to $\mathcal C$. By \eqref{eq:topsymbol}, its component of $u$-degree
$D$ is the corresponding orbit sum multiplied by $\delta_{\mathcal C}(u)$
and by the order of the stabilizer of the basis element. Dividing
each product by the appropriate stabilizer order gives a linear
combination whose component of $u$-degree $D$ is $H$.
Each product has degree $(\deg f-D)+A+M(\mathcal C)=\deg f$ in the
original variables.

Subtract this linear combination from $f$. The group $H_\gamma$
acts transitively on partitions with the same multiset of contents
as $\mathcal C$, so the subtraction cancels the leading component
for all of them. By Lemma~\ref{lem:tests} no larger pair in
\eqref{eq:maxpair} can arise, and the leading components for other
multisets at the same pair are unchanged. There are only finitely
many such multisets. Once we cancel them all, either the remainder
is zero or the maximal pair decreases strictly. Since
$0\le A\le\deg f$ and $1\le s\le V_\gamma$, the process terminates.
The unit accounts for the empty content.
\end{proof}

\subsection{Taking the logarithm}
\begin{proof}[Proof of Theorem~\ref{thm:char} and \eqref{eq:mainformula}]
Taking graded dimensions in \eqref{eq:sym} and using
\eqref{eq:gordon}, we obtain
\begin{equation}\label{eq:symmetricseries}
 \sU(Z;t^{-1})=\sum_\gamma t^{-L_\gamma}W_\gamma(t) Z^\gamma
  =\Exp\left(\sum_{\gamma\ne0}
       \frac{t^{-L_\gamma} K_\gamma(t)}{1-t} Z^\gamma\right).
\end{equation}
Indeed, the powers of $c_\gamma$ contribute $(1-t)^{-1}$ to
the Hilbert series of the generators. Each basis element of shifted
degree $r$ and content $\gamma$ contributes $(1-t^r Z^\gamma)^{-1}$
to the series of the symmetric algebra. The product of these factors
is the plethystic exponential in \eqref{eq:symmetricseries}, with
$\psi_m(t)=t^m$. For each fixed content there are only finitely
many decompositions into nonzero contents, and the generators of
each content have degrees bounded below. Thus the coefficients
are well-defined Laurent series. They are rational functions of
$t$ by \eqref{eq:gordon}.

Apply $\Log$ to \eqref{eq:symmetricseries}, multiply by $t^{-1}-1$
and extract the coefficient of $Z^\gamma$ for $\gamma\ne0$. We
obtain $A_\gamma(t^{-1})=t^{-L_\gamma-1}K_\gamma(t)$, which proves
\eqref{eq:character}.

If $G_\gamma$ is connected, the complement of each edge set $D$
in the definition of $\Psp(G_\gamma)$ has at least $V_\gamma-1$
edges. Hence $\cK_\gamma$ is concentrated in degrees at most
$b(G_\gamma)$. If $G_\gamma$ is disconnected, then $\cK_\gamma=0$.
The identity $L_\gamma+1=\beta_\lambda+b(G_\gamma)$ in \eqref{eq:L}
now gives \eqref{eq:mainformula}.
\end{proof}

\section{Spanning trees and root multiplicities}\label{sec:bottom}
We prove \eqref{eq:mainbottom} by dividing a polynomial of degree
$b(G)$ in $\cK_\gamma$ by the product of the edge differences.
Each term of the resulting sum is a fraction indexed by a spanning
tree. We shall see that the cut bounds account for the commutation
relations and the diagonal conditions for the Serre relations.

Let $\eps_i$ be the unit vector at $i$. We use the symmetric form
$(\ ,\ )_Q$ with diagonal entries $2-2g_i$ and off-diagonal entries
$-c_{ij}$. In the grading by dimension vectors we have
$\deg_Q \mathsf{u}_{i,k}=k\eps_i$ and $\deg_Q \mathsf{u}_j=\eps_j$. In
$\nn_Q^{\rm BB,+}$ two generators commute if their degrees are
orthogonal. For a real vertex $j$ and a type $t\ne j$ we have the
\emph{Serre relation}
\begin{equation}\label{eq:serre}
 (\ad \mathsf{u}_j)^{m+1}\mathsf{u}_t=0,\qquad m=-(\eps_j,\deg_Q \mathsf{u}_t)_Q,
\end{equation}
where $(\ad u)v=[u,v]$. These are all the relations
\cite[\S\S3 and 7.6.1]{DHS}. In particular, $m=c_{jl}$ for
$t=l\in J$ and $m=k c_{ji}$ for $t=(i,k)$. For the more general
data of Section~\ref{sec:generaldata}, we use the same presentation
with $m=|\sigma_{tj}|$ for a core type $t$. Thus $\mathsf{u}_j$ commutes
with $\mathsf{u}_t$ when $\sigma_{tj}$ is empty. The relations among the
core generators are unchanged.

\subsection{A residue pairing}
Let $V$ be a set of $N\ge1$ letters with coordinates $\xi_v$.
For each tree $T$ on $V$ choose an ordering $(a,b)$ of the ends of
each edge. The corresponding \emph{simple fraction} for the braid
arrangement is $\varphi_T=\prod_{(a,b)}(\xi_a-\xi_b)^{-1}$. We
call this the \emph{tree fraction} of $T$. For a single letter
the product is $1$. We pair the $\Q$-span $\cT(V)$
of these fractions with the \emph{multilinear component} of the
free Lie algebra on $V$, in which each letter occurs once.

Given $\varphi\in\cT(V)$ and a Lie word, choose an innermost bracket
$[a,b]$. Take the residue
$\Res_{a,b}\varphi=((\xi_a-\xi_b)\varphi)|_{\xi_a=\xi_b}$ and replace
$[a,b]$ by a single letter with the common coordinate. Repeat until one
letter remains. On $\varphi_T$ this operation contracts the edge
between $a$ and $b$ with the sign determined by its ordering, and
gives zero if there is no such edge. Disjoint contractions commute.
Reversing a bracket changes the sign. To check Jacobi, first contract
the three subwords involved. Only a tree inducing a path on the three
resulting letters can contribute. The two nonzero terms contract the
same path with opposite signs.

This realizes the configuration pairing of Sinha \cite[Theorem~1.8]{Sinha}. See also Walter
\cite[\S3]{Walter}. The path basis and dual iterated residues
in the following proof are the type~$A$ bases of Baldoni-Silva
and Vergne \cite[\S\S3--4]{BV}, in coordinates $\xi_v-\xi_o$
relative to a fixed letter $o$.

\begin{lemma}\label{lem:residuepair}
The residue pairing is perfect and equivariant under relabeling.
\end{lemma}
\begin{proof}
For $N=1$ the assertion is immediate. For $N>1$ the fractions of
paths ending at $o$ span $\cT(V)$. Indeed, root a tree at $o$ and,
whenever two vertices have the same parent, use
the identity
\[ \frac1{(a-c)(b-c)} =\frac1{(a-b)(b-c)}+\frac1{(b-a)(a-c)} \]
with $c$ the coordinate of the parent. In each term the sum of the
distances to $o$ increases strictly. It is bounded, so we eventually
obtain paths. The fraction of the path $v_1,\ldots,v_{N-1},o$,
with the ends of each edge ordered along the path, pairs to one with
$[v_1,[\dots,[v_{N-1},o]\dots]]$ and to zero with every other
ordering ending at $o$. These Lie words span by Jacobi. Indeed,
move the subword containing $o$ to the right and use
$[[a,b],c]=[a,[b,c]]-[b,[a,c]]$ to shorten the left subword.
The two spanning families are therefore dual bases. The definition
of the pairing commutes with relabeling.
\end{proof}

\subsection{The graph and the commutation relations}
For a graph $G$ on $V$, let $D_G=\prod_{a\in E(G)}\ell_a$, with a
factor for each parallel edge. We claim that the fractions in
$\cT(V)$ regular along $\xi_v=\xi_w$ for every nonadjacent pair
$v,w$ are spanned by the fractions of spanning trees of $G$.
Every such tree gives a fraction with this property. Conversely,
suppose $\varphi$ has the stated regularity. All possible poles
are simple, so $D_G\varphi$ is a polynomial. Every tree on $V$ has
an edge across each nontrivial cut. Thus when we translate a
nonempty proper subset $S$ of the variables by $u$, each tree
fraction vanishes at $u=\infty$. It follows that
$\deg_S(D_G\varphi)<|\partial S|$. By translation
invariance and Lemma~\ref{lem:cut}, $D_G\varphi$ belongs to
$\Psp(G)$. For disconnected $G$ this proves $\varphi=0$.
Otherwise $D_G\varphi$ is homogeneous of degree $b(G)$. Every
product of this degree in the definition of $\Psp(G)$ is, up to
sign, $D_G\varphi_T$ for a spanning tree $T$ of $G$. Division by
$D_G$ proves the claim.

Now take $G=G_\gamma$ and identify all letters of each type.
The component of content $\gamma$ in the free Lie algebra on the
types is the space of coinvariants of the multilinear component
under $H_\gamma$. To see this, polarize a word by summing over all
ways to label its occurrences within each type. Polarization followed
by identification multiplies the word by $|H_\gamma|$. In the other
order the composite is the sum of the group elements. Over $\Q$
this proves the assertion. Dualizing gives invariants. The product
$D_G$ is invariant under $H_\gamma$ with the orientations used
in \eqref{eq:block}, since edge multiplicities within a type are even.

A fraction annihilates all words containing a given bracket of two
letters precisely when its residue on their diagonal vanishes.
Indeed, after contracting the bracket, we can pair with every
multilinear word on the remaining letters and the merged letter.
Lemma~\ref{lem:residuepair} then applies. Thus commutation of
orthogonal generators requires regularity on the corresponding
diagonals. Two occurrences of the same type also have zero residue
by symmetry. In particular there are no poles between variables of
a single real color. We conclude that multiplication by $D_G$
identifies the dual of the quotient by the commutation relations
in content $\gamma$ with $\Psp(G)^{H_\gamma}[b(G)]$.

\subsection{The Serre relations and diagonal orders}
Fix $j\in J$ and a type $t\ne j$, and let $m$ be as in
\eqref{eq:serre}. We test the relation on invariant linear
combinations $\varphi$ of fractions of spanning trees of $G$.

\begin{lemma}\label{lem:serrepole}
The functional defined by $\varphi$ annihilates the ideal generated
by \eqref{eq:serre} if and only if the following holds for every
occurrence of type $t$, with coordinate $x$. Whenever we set any
$a\ge1$ variables of color $j$ equal to $Y$, the pole at $Y=x$
has order at most $\min(a,m)$.
\end{lemma}
\begin{proof}
The ideal is spanned by successive brackets of the relation with
arbitrary Lie words. Give the occurrences in such a bracket distinct
labels. By invariance, every labeling gives the same pairing.
After we contract $m+1$ letters of type $j$ successively onto $x$,
the remaining word can be any multilinear word in the merged letter
and the unused letters. By Lemma~\ref{lem:residuepair} the required
condition is precisely that each such iterated residue vanish.

Choose $a$ variables $y_1,\ldots,y_a$ of color $j$ and write
$v_s=y_s-x$. Near $v_1=\cdots=v_a=0$ we can write
$\varphi=B(v_1,\ldots,v_a)/(v_1\cdots v_a)$.
Here $B$ is a formal power series over the field of rational functions
in the remaining coordinates, including $x$. Such an expansion exists
because the poles are simple and there are none between the $y_s$.
Vanishing of the residue for a subset of $m+1$ indices means that
$B$ vanishes when the corresponding variables are set to zero.
Each monomial of $B$ must therefore involve at least $a-m$ distinct
variables. On setting all $y_s=Y$, the pole at $Y=x$ has order at
most $\min(a,m)$. Conversely, take $a=m+1$. The coefficient of
$(Y-x)^{-a}$ is exactly $B(0)$, so the bound forces the required
residue to vanish for every choice of the $m+1$ variables.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:graph}]
Write $f=D_G\varphi$. First take $t=(i,k)$ and $c=c_{ij}>0$.
When $a$ variables of color $j$ coincide at $Y$, the factor $Y-x$
has multiplicity $ca$ in $D_G$. Thus the required vanishing of $f$
to order at least $c(a-k)_+$ is equivalent to a pole of order at
most $c\min(a,k)$ in $\varphi$. Each variable can contribute at
most a simple pole. Hence the bound is $\min(a,ck)$, as in
Lemma~\ref{lem:serrepole}. For $c=0$ the commutation relation
already imposes regularity.

For two distinct real colors $j,t$ we can take $k=1$ in the same
argument. This gives the condition when a single variable of color
$t$ meets $a$ variables of color $j$. Now consider groups of sizes
$a\ge b$ in these colors. After identifying the first
group with $Y$, the numerator is divisible by
$\prod_{s=1}^b(Y-z_s)^{c_{jt}(a-1)}$, where $z_s$ are the variables
of the second group. Indeed, the individual factors are relatively
prime before we identify the $z_s$. On their common diagonal we
obtain the exponent $c_{jt}(ab-\min(a,b))$. The converse follows
by taking one group of size one. The factors for distinct pairs of
groups are relatively prime, giving all of \eqref{eq:wheel0}.

For a general framing partition $\sigma_{tj}$, the condition
\eqref{eq:orders} allows a pole of order at most
$\sum_{k\in\sigma_{tj}}\min(a,k)$ at $Y=x$. Taking the minimum
with $a$ gives $\min(a,|\sigma_{tj}|)$, as required by the lemma.
This proves the perfect pairing, and \eqref{eq:mainformula} gives
\eqref{eq:mainbottom}.
\end{proof}

\subsection{Two specializations}
For a loopless quiver the presentation above is the usual positive
Kac--Moody presentation \cite[Theorem~9.11]{Kac}. Thus
\eqref{eq:collapse}, \eqref{eq:mainformula}, and \eqref{eq:mainbottom}
prove positivity and the constant-term formula directly from Hua's
identity.

For a general quiver $Q$ write $(\nn_Q^{\rm BB,+})_d$ for the sum
of the components of contents $\gamma$ with $\dvec(\gamma)=d$.
Let $A^1_{Q,d}(q)$ count isomorphism classes of absolutely
indecomposable \emph{$1$-nilpotent representations} of dimension
$d$ over $\mathbb F_q$. Here $1$-nilpotence means that at each
vertex the loops strictly lower a common flag. Summing
\eqref{eq:mainbottom} and applying the theorem of
Bozec, Schiffmann, and Vasserot \cite[Theorem~6.2 in the preprint]{BSV}
gives
\begin{equation}\label{eq:bsvid}
 \sum_{\lambda\in\mathcal D(d)}[q^{\beta_\lambda}]A_{Q,\lambda,e}
   =\dim(\nn_Q^{\rm BB,+})_d=A^1_{Q,d}(0).
\end{equation}
The degrees on the left depend on the label. For the related
constant-term problem with nilpotence along all oriented cycles
see \cite{Gosmann}.

Suppose $d_I\ne0$. Only the label with one part at each occupied
imaginary vertex has $\beta_\lambda=\nu_Q(d)$. Its component is the
root space in dimension $(\mathbf1,e)$ of the compression
$Q^\flat_\lambda$. Indeed, each imaginary generator in this content
occurs once, so the additional
Serre relations at these vertices cannot enter the component
\cite[Proposition~4.1]{First}. This recovers the formula for
$[q^{\nu_Q(d)}]A_{Q,d}$ in \cite{First}. In Section~\ref{sec:support}
we prove its nonvanishing whenever $A_{Q,d}\ne0$.

\section{Nilpotent framings}\label{sec:framed}
Let $P$ be a loopless quiver on $J$ and let $\bnu=(\nu_j)_{j\in J}$
be a nilpotent framing. At vertex $j$, the space of linear maps
intertwining a nilpotent endomorphism of Jordan type $\tau_j$ with
the framing endomorphism of type $\nu_j$ has dimension
$\langle\tau_j,\nu_j\rangle$. Indeed, a map between Jordan blocks of
sizes $a$ and $b$ is determined by the image of a cyclic vector,
which may be any vector in the kernel of the $a$th power of the
second block. This kernel has dimension $\min(a,b)$.

For a tuple $\tau$ of partitions on $J$, write
$|\tau|=(|\tau_j|)_{j\in J}$ and $\bX^{|\tau|}=\prod_j X_j^{|\tau_j|}$.
The exponent in Hua's series for $P$ is
\[ B_P(\tau)=-\sum_{j\in J}\langle\tau_j,\tau_j\rangle+\sum_{j<j'}c_{jj'}\langle\tau_j,\tau_{j'}\rangle. \]
Following \cite[\S2]{First}, we define the \emph{framed series}
and its normalization by
\begin{equation}\label{eq:framing}
 \ZZ_{\bnu}(\bX;q)=
 \sum_{\tau}
 \frac{q^{B_P(\tau)+\sum_j\langle\tau_j,\nu_j\rangle}\bX^{|\tau|}}
 {\prod_{j\in J,\,k\ge1}(q^{-1};q^{-1})_{m_k(\tau_j)}},
 \qquad \TT_{\bnu}=\frac{\ZZ_{\bnu}}{\ZZ_0}.
\end{equation}
Here $0$ denotes the tuple of empty partitions.
By \cite[Theorem~2.1]{First}, the coefficients of $\TT_{\bnu}$ are
in $\Z[q]$, and their values at $q=0$ depend only on the sizes
$|\nu_j|$. We will prove nonnegativity and compare the coefficients
for different Jordan types.

Framings by partitions also occur in extensions of Hausel's series
in the study of fermionic forms
\cite[\S6.3.3]{BG}, \cite[\S4.1 and Appendix~B]{DR}.
For example, for a loopless affine quiver of type $A$, the function
$r$ of Dorey and Roehl \cite[(B.1)]{DR} satisfies
\[ r(\bnu',q^{-1},\bX)=\ZZ_{\bnu}(\bX;q^{-1}),\qquad \bnu'=(\nu_j')_{j\in J}. \]
Indeed, conjugating the summation partitions in \eqref{eq:framing}
gives their formula, since
$\langle\tau_j,\nu_j\rangle=\sum_{s\ge1}\tau'_{j,s}\nu'_{j,s}$
and $m_s(\tau_j)=\tau'_{j,s}-\tau'_{j,s+1}$.

\subsection{A distinguished vertex}
For $e\in\N^J$, adjoin to the occurrence graph of $P$ at $e$ a
distinguished vertex $*$ with coordinate $x$. Join $*$ to each
occurrence at $j$ by $\ell(\nu_j)$ edges. Write $G(\bnu,e)$ for
the resulting graph and $M$ for its number of edges. Since
$|e|=\sum_j e_j$, we have $b(G(\bnu,e))=M-|e|$.

Let $\cK_{\bnu,e}^*$ consist of the polynomials in
$\Psp(G(\bnu,e))$ that are symmetric in the roots at each $j$
and satisfy the divisibilities of \eqref{eq:wheel0} between vertices
of $J$, together with the following condition at $*$. When $b$
roots at $j$ are set equal to $Y$, the specialization must be
divisible by $(Y-x)^{h_j(b)}$, where
$h_j(b)=\sum_{k\in\nu_j}(b-k)_+$. In calculations we may set $x=0$,
since translation invariance recovers the polynomial from this
specialization.

\begin{proposition}\label{prop:framed}
For every $e\in\N^J$ we have
\begin{equation}\label{eq:framedmodel}
 [\bX^e]\TT_{\bnu}(\bX;q)=q^{M-|e|}\Hilb(\cK_{\bnu,e}^*;q^{-1}).
\end{equation}
\end{proposition}
\begin{proof}
We extract the linear term in a new variable, as in
\cite[proof of Theorem~6.3]{Mozgovoy}. Adjoin to $P$ a vertex
with one loop. At this vertex use only the type $p$ of length
one and take $\sigma_{pj}=\nu_j$ as in Section~\ref{sec:generaldata}.
With $z=z_p$, formula \eqref{eq:source} gives
$\sU=\ZZ_0+z\ZZ_{\bnu}/(1-q^{-1})$ modulo $z^2$. Only the identity
Adams operation contributes to $[z]\Log\sU$, so
$(q-1)[z]\Log\sU=q\,\TT_{\bnu}$. For one occurrence of $p$ we have
$L_\gamma=M-|e|$ and $\cK_\gamma=\cK_{\bnu,e}^*$. Comparing the
coefficients of $\bX^e$ and dividing by $q$ gives
\eqref{eq:framedmodel} by \eqref{eq:character}.
\end{proof}

\begin{proposition}\label{prop:framedcomparison}
For every nilpotent framing $\bnu$ and every $e\in\N^J$ we have
$[\bX^e]\TT_{\bnu}\in\N[q]$. If $\bnu$ and $\brho$ satisfy
\[ \sum_{k\in\nu_j}\min(b,k)\le\sum_{k\in\rho_j}\min(b,k)\qquad(j\in J,\ b\ge1), \]
then $[\bX^e]\TT_{\bnu}\le [\bX^e]\TT_{\brho}$ coefficientwise.
\end{proposition}
\begin{proof}
Every connected spanning subgraph of $G(\bnu,e)$ has at least
$|e|$ edges. Thus the central zonotopal space has no terms of
degree greater than $M-|e|$, giving the first assertion by
\eqref{eq:framedmodel}.

For the comparison, let $\delta_j=\ell(\rho_j)-\ell(\nu_j)$.
The case $b=1$ gives $\delta_j\ge0$. We multiply by
\begin{equation}\label{eq:framingmap}
 \prod_{j\in J}\prod_{s=1}^{e_j}(y_{j,s}-x)^{\delta_j}.
\end{equation}
In each product spanning the central space, the new factors
account for all the additional edges, leaving the connected
complement unchanged. On setting $b$ roots
at $j$ equal to $Y$, we gain $b\delta_j$ powers of $Y-x$. By
\eqref{eq:orders} and the hypothesis, the required exponent increases
by at most $b\delta_j$. The conditions between vertices of $J$ do
not change. Thus multiplication embeds $\cK_{\bnu,e}^*$ into
$\cK_{\brho,e}^*$. Its degree $\sum_j e_j\delta_j$ is exactly
the increase in $M$ in \eqref{eq:framedmodel}.
\end{proof}

\begin{corollary}\label{cor:semisimple}
Fix the sizes $w_j=|\nu_j|$. Write $\bnu^{\max}$ for the tuple
whose $j$th partition is $(w_j)$ if $w_j>0$ and empty otherwise.
Let $P(w)$ be obtained from $P$ by adjoining a vertex with $w_j$
arrows to each $j$. Then, coefficientwise,
\[ [\bX^e]\TT_{\bnu^{\max}}\le [\bX^e]\TT_{\bnu}\le A_{P(w),(e,1)}(q). \]
\end{corollary}
\begin{proof}
The sum $\sum_{k\in\nu_j}\min(b,k)$ counts the boxes in the first
$b$ columns of $\nu_j$. Since conjugation reverses dominance,
the hypothesis of Proposition~\ref{prop:framedcomparison} at fixed
sizes is equivalent to $\brho\le\bnu$. For $w_j>0$ the largest
partition is $(w_j)$ and the smallest is $(1^{w_j})$.
The latter gives the \emph{semisimple framing}, in which each
endomorphism is zero. In this case $h_j(b)=w_j(b-1)$, precisely
the order imposed by a real vertex of dimension one joined to
$j$ by $w_j$ arrows. Applying Theorem~\ref{thm:graph} to $P(w)$
identifies the upper bound with the coefficient for this framing,
as in \cite[Theorem~2.1]{First}.
\end{proof}

\begin{example}
Take $P$ to be a single vertex without arrows and let $e=2$.
The complement of a set of edges in $G(\nu,2)$ is connected if
and only if it contains at least one edge at each of $y_1,y_2$.
Thus, after setting $x=0$, the invariant central space consists of
the symmetric polynomials of degree at most $\ell(\nu)-1$ in each
variable. We need only require that $Y^{h(2)}$ divide $f(Y,Y)$.
For $|\nu|=3$ we obtain
\[
\begin{array}{ccll}
\toprule
 \nu & h(2)& \Hilb(\cK_{\nu,2}^*;t) & [X^2]\TT_{\nu}\\
\midrule
 (3)&0&1&1\\
 (2,1)&1&t+t^2&1+q\\
 (1,1,1)&3&t^2+t^3+t^4&1+q+q^2\\
\bottomrule
\end{array}
\]
For $\nu=(1,1,1)$ the degree-two subspace is spanned by $(y_1-y_2)^2$.
For two vertices joined by one arrow and $e=(2,2)$ we need only
the partitions $\varnothing,(1),(2),(1,1)$ at each vertex in
\eqref{eq:framing}. The framings $((3),(1))$ and $((2,1),(1))$
give coefficients $2+q$ and $2+3q+2q^2$, respectively.
\end{example}

\subsection{The contribution of a one-part partition}
Suppose $Q$ has one imaginary vertex, of dimension $n>0$, with
$g$ loops and $m_j$ arrows between it and $j\in J$.
For the partition $(n)$ the graph and the diagonal conditions are
those of Proposition~\ref{prop:framed} with $\nu_j=(n^{m_j})$.
Since $\beta_{(n)}=(g-1)n+1$, we obtain
\begin{equation}\label{eq:rowframe}
 q^{-((g-1)n+1)}A_{Q,(n),e}(q)=[\bX^e]\TT_{\bnu}(\bX;q).
\end{equation}
By Corollary~\ref{cor:semisimple}, the left side of \eqref{eq:rowframe}
is bounded above by the Kac polynomial of the loopless compression
of \cite{First}. Its extra vertex has $nm_j$ arrows to $j$.
Other partitions can already contribute in the next degree, as
we will see in Section~\ref{sec:examples}.

\section{Graded modules for the loopless subquiver}\label{sec:action}
We now realize the comparison at fixed framing sizes by an inclusion
of graded modules. We use the split form of $\g_P$ over $\Q$ with
its full Cartan subalgebra. Write $\alpha_i^\vee$ for the simple
coroot at $i$ and choose fundamental weights $\omega_j$ with
$\omega_j(\alpha_i^\vee)=\delta_{ij}$, where $\delta_{ij}$ is the
Kronecker delta.

Fix a label $\lambda$ with nonempty core. For a core occurrence $v$
of type $p$, write $x_v$ for its coordinate and
$\sigma_{vi}=\sigma_{pi}$ for its framing partition at $i\in J$
as in Section~\ref{sec:generaldata}. Thus all occurrences of the
same type have the same framing. We write
\[ w_{vi}=|\sigma_{vi}|,\qquad w_i=\sum_v w_{vi},\qquad \Lambda=\sum_{i\in J}w_i\omega_i,\qquad \alpha(e)=\sum_{i\in J}e_i\alpha_i. \]
Here and throughout this section $v$ ranges over the core. For the
original quiver $w_i=\sum_{j\in I}c_{ji}d_j$. We also use
$C_{vi}(a)=\sum_{k\in\sigma_{vi}}\min(a,k)$, the number of boxes
in the first $a$ columns of $\sigma_{vi}$, with $C_{vi}(0)=0$.

Let $G_e$ be the occurrence graph for this core and dimension
vector $e$ on $J$. We give $\cK_{\lambda,e}$ the \emph{normalized
grading} in which a homogeneous polynomial of degree $l$ has
degree $b(G_e)-l$. Its Hilbert series in this grading is
$\Phi_{\lambda,e}(q)=q^{-\beta_\lambda}A_{Q,\lambda,e}(q)$ for
the original framings by \eqref{eq:mainformula}. For general
framings we use $\Phi_{\lambda,e}$ for the same reversed Hilbert
series $q^{b(G_e)}\Hilb(\cK_{\lambda,e};q^{-1})$.

\begin{theorem}\label{thm:generalaction}
The graded space $\cV=\bigoplus_{e\in\N^J}\cK_{\lambda,e}$ admits
the structure of an integrable $\g_P$-module in category $\mathcal O$
with graded character
\[ \ch_q\cV=\sum_{e\in\N^J}\Phi_{\lambda,e}(q)\,\mathrm e^{\Lambda-\alpha(e)}. \]
If we change the framing partitions at fixed sizes $w_{vi}$ so that
every $C_{vi}(a)$ weakly increases, the original module embeds in
the new one as a graded submodule.
\end{theorem}

\subsection{A common polynomial space}
For each $e$ we embed the spaces for all framings of the given
sizes in a single central zonotopal space. Let $\widetilde G_e$
be the graph obtained by replacing each $\sigma_{vi}$ by
$(1^{w_{vi}})$. Denote the set of roots at $i$ by
$Y_i=\{y_{i,1},\ldots,y_{i,e_i}\}$. For the additional edges in
$\widetilde G_e$ we multiply by the corresponding differences,
\[ M_e=\prod_{v,i}\prod_{y\in Y_i}(y-x_v)^{w_{vi}-\ell(\sigma_{vi})},\qquad V_e=M_e\cK_{\lambda,e}. \]

We claim that $V_e$ consists of the polynomials $f\in\Psp(\widetilde G_e)$
invariant under permutations of equal types and satisfying two sets
of divisibilities. Between vertices of $J$ we impose the conditions
in \eqref{eq:wheel0}. For each core vertex $v$ and each subset
$S\subseteq Y_i$ of size $a\ge1$ we require
\begin{equation}\label{eq:cap}
 (Y-x_v)^{aw_{vi}-C_{vi}(a)}\ \bigm|\ \left.f\right|_{y=Y\ (y\in S)}.
\end{equation}
Indeed, multiplying by $M_e$ preserves the connected complement
of each product of edge differences spanning $\Psp(G_e)$.
On the indicated diagonal we gain
$a(w_{vi}-\ell(\sigma_{vi}))$ powers of $Y-x_v$. Adding these
to the exponent in \eqref{eq:orders} gives \eqref{eq:cap}.

Conversely, taking $a=1$ in \eqref{eq:cap} forces $M_e$ to divide
$f$. Division lowers the translation degree at each cut by the
number of additional edges crossing it. The quotient therefore
lies in $\Psp(G_e)$ by Lemma~\ref{lem:cut}. On each diagonal
cancellation restores the orders in \eqref{eq:orders}. The factors
between distinct real vertices are coprime to the specialized $M_e$, so their required powers still divide
the quotient. This proves the claim.

Since $\deg M_e=b(\widetilde G_e)-b(G_e)$, a homogeneous $f\in V_e$
has normalized degree $b(\widetilde G_e)-\deg f$. Increasing the
numbers $C_{vi}(a)$ weakens \eqref{eq:cap} and gives inclusions
of graded spaces. We will construct the action on $\bigoplus_e V_e$
using only the sizes $w_{vi}$ and transport it to $\cV$ by the
isomorphisms $f\mapsto M_e f$.

\subsection{The raising and lowering operators}
For $i\in J$ define
\[ P_i(z)=\prod_v(z-x_v)^{w_{vi}}\prod_{j\ne i}\prod_{t\in Y_j}(z-t)^{c_{ij}},\qquad D_i=\deg_z P_i=w_i+\sum_{j\ne i}c_{ij}e_j. \]
The number $D_i$ is the valency of a new root added at $i$.
Neither $P_i$ nor $D_i$ depends on $Y_i$.

For $f\in V_e$ we first define two operators without signs.
If $e_i=0$ or $D_i=0$, take $E_i^0 f=0$. Otherwise choose a root
$z\in Y_i$ and let $E_i^0 f=[z^{D_i-1}]f$, viewed as a polynomial
on $\widetilde G_{e-\eps_i}$ by relabeling the remaining roots.
Symmetry makes this independent of the choice of $z$.

For $F_i^0 f$ let $Y_i^+$ denote the set of $e_i+1$ roots at $i$
in $\widetilde G_{e+\eps_i}$. For $z\in Y_i^+$ write
$f(\widehat z)$ for $f$ evaluated on $Y_i^+\setminus\{z\}$ at $i$,
with all other variables unchanged. With $P_i'$ denoting the
derivative of $P_i$, define
\begin{equation}\label{eq:F}
 F_i^0 f=\sum_{z\in Y_i^+} f(\widehat z)
 \left(P_i'(z)-2P_i(z)\!\!\sum_{t\in Y_i^+\setminus\{z\}}\frac1{z-t}\right).
\end{equation}

We use the orientation of $P$ to choose signs. For every $e$ let
\[ s_i(e)=(-1)^{e_i+w_i+\sum_{j\to i}e_j},\qquad F_i|_{V_e}=s_i(e)F_i^0,\qquad E_i|_{V_{e+\eps_i}}=s_i(e)E_i^0, \]
where the sum runs over arrows of $P$ ending at $i$, counted with
multiplicity. Thus the lowering map from $V_e$ to $V_{e+\eps_i}$
and the raising map in the reverse direction have the same sign.
As before, $E_i$ is zero on $V_e$ when $e_i=0$. The Cartan
subalgebra acts on $V_e$ by the weight $\Lambda-\alpha(e)$.

Adding one root at $i$ changes $b(\widetilde G_e)$ by $D_i-1$.
This is also the change in polynomial degree under $F_i$ for
a nonzero output of \eqref{eq:F}. Removing a root and extracting
the indicated coefficient decrease both quantities by $D_i-1$.
Thus both operators preserve normalized degree. We next check
that they take values in the indicated spaces.

\subsection{Preservation of the polynomial spaces}
Suppose $e_i,D_i>0$. The cut at $z\in Y_i$ gives
$\deg_z f\le D_i-1$ for $f\in V_e$. In any of the products spanning
$\Psp(\widetilde G_e)$ that attain this degree, exactly one edge
incident to $z$ lies in the connected complement. The coefficient
of $z^{D_i-1}$ is, up to sign, the product of the factors not
involving $z$. Its complement is still connected, since we have
removed a leaf. Thus $E_i^0 f\in\Psp(\widetilde G_{e-\eps_i})$.
The symmetries and divisibilities in the remaining variables pass
to this coefficient, so $E_i^0 f\in V_{e-\eps_i}$.

For $F_i^0$ the apparent poles at $z=t$ in \eqref{eq:F} cancel
in pairs by symmetry. The resulting polynomial is invariant under
permutations of equal types and under simultaneous translation.
To check the cut bounds, translate the variables on one side of a
cut by $u$ and consider a summand indexed by $z$. If both sides
remain nonempty after removing $z$, then $f(\widehat z)$ satisfies
the strict bound for the smaller cut. The degree at infinity in
$u$ of the factor multiplying it is at most the degree in $u$ of
$P_i(z)$, which counts the new edges crossing the cut. Indeed, a
derivative omits one factor and each reciprocal is bounded at
infinity. If $z$ is alone on its side, $f(\widehat z)$ is independent
of $u$ by translation invariance. All $D_i$ incident edges cross
the cut, and differentiation or division by $z-t$ lowers the
degree by one.
Thus the sum satisfies every strict cut bound.

It remains to verify the divisibilities involving $i$. Set a group
of $a$ roots at $i$ equal to $Y$. Let $X$ be either $x_v$ or the
common value of $b$ roots at $j\in J\setminus\{i\}$. Leave all
other variables independent. Write $p$ for the order of vanishing
of $P_i(z)$ at $z=X$. In the first case $p=w_{vi}$ and we take
$C(r)=C_{vi}(r)$. In the second $p=bc_{ij}$ and we take
$C(r)=c_{ij}\min(r,b)$. In both cases the required order at
$Y=X$ is $h(a)$, where $h(r)=rp-C(r)$ for $r\ge0$.

Let $U\subseteq Y_i^+$ consist of the roots outside the group.
The summands with $z\in U$ already have order at least $h(a)$.
For $z$ in the group let $B(Y)$ be the specialization of
$f(\widehat z)$ obtained by setting the other $a-1$ roots of
the group equal to $Y$ and making the prescribed substitution at
$X$. Before specializing, pair the terms with denominators $z-t$
and $t-z$ inside the group. For $a>1$ we then have on the diagonal
\[ \left.\frac{P_i(z)f(\widehat z)-P_i(t)f(\widehat t)}{z-t}\right|_{\rm diag}=P_i'(Y)B(Y)-\frac{P_i(Y)B'(Y)}{a-1}. \]
Indeed, the $a-1$ partial derivatives contributing to $B'$ agree
by symmetry. Summing over the $\binom a2$ pairs and including the
remaining terms with $z$ in the group gives
\[ a\left((2-a)P_i'(Y)B(Y)+P_i(Y)B'(Y)-2P_i(Y)B(Y)\sum_{t\in U}\frac1{Y-t}\right). \]
The formula also holds for $a=1$, when $B'=0$.

Since $f\in V_e$, the order of $B$ at $Y=X$ is at least $h(a-1)$.
If $C(a)>C(a-1)$, then $p+h(a-1)-1\ge h(a)$, which suffices.
Otherwise $C(a-1)=C(a)=p$, since the $a$th and all subsequent
columns are empty. For $p=0$ there is no condition. For $p>0$ the
only possible term of order below $h(a)$ has order $h(a)-1$.
Its coefficient vanishes because $h(a-1)=(a-2)p$, so that
$(2-a)p+h(a-1)=0$. This proves the required order.
The divisibilities away from $i$ follow from those for $f$, as
the denominators in \eqref{eq:F} involve only roots at $i$.
Since $F_i^0 f$ is a polynomial, the pairwise conditions imply
the simultaneous ones by relative primality.

\subsection{The defining relations and integrability}
To check the commutators we divide by the full edge product
$\widetilde D_e$ of $\widetilde G_e$. For an arrow of $P$ use
the variable at the tail minus the variable at the head. For a
framing edge use $x_v-y$, and within the core orient the differences
by a fixed order on types. Between occurrences of the same type
orient all parallel edges alike. Their even multiplicity makes the
choice of direction immaterial. For $f\in V_e$ write
$R_f=(-1)^{\sum_j\binom{e_j}{2}}f/\widetilde D_e$.
The singleton cuts give $R_f=O(x^{-1})$ at infinity in each root
$x$ at a real vertex. Adding a root $z$ at $i$ multiplies the edge
product by $(-1)^{w_i+\sum_{j\to i}e_j}P_i(z)$. The change in the
binomial exponent supplies the factor $(-1)^{e_i}$ in $s_i(e)$.
Since $P_i$ is monic of degree $D_i$, for $e_i>0$ and $x\in Y_i$
the coefficient of $x^{-1}$ in $R_f$ at infinity is $R_{E_i f}$.
For the lowering operator, the logarithmic derivative of $P_i$ in
\eqref{eq:F} gives
\begin{equation}\label{eq:fraclower}
 R_{F_i f}=\sum_{z\in Y_i^+}R_f(\widehat z)
 \left(\sum_v\frac{w_{vi}}{z-x_v}
 +\sum_{j\ne i}\sum_{t\in Y_j}\frac{c_{ij}}{z-t}
 -2\sum_{t\in Y_i^+\setminus\{z\}}\frac1{z-t}\right).
\end{equation}
These formulas agree with the operators on polydifferentials in
Looijenga's construction \cite[\S2, Lemma~2.12 and the preceding
formula in the preprint]{Loo}. The point indexed by $v$ there
has coordinate $x_v$ and weight $\sum_i w_{vi}\omega_i$. Taking
the coefficient of $x^{-1}$ corresponds to minus the residue of
$R_f\,dx$ at infinity. Here the cut bounds and the diagonal orders
specify the graded subspaces preserved by the operators.

Extract the coefficient of $x^{-1}$ in \eqref{eq:fraclower}, where
$x$ is the added root at $i$. The summand with $z=x$ contributes
$(D_i-2e_i)R_f$. For $z\ne x$, the term $-2/(z-x)$ multiplies a
function already of order $O(x^{-1})$, so it contributes nothing.
The remaining terms give $R_{F_iE_i f}$. In the calculation of
$E_iF_j$ for $j\ne i$, we extract at an existing root $x$ at $i$.
There is no summand with $z=x$, and the term $c_{ij}/(z-x)$
again contributes nothing. If $e_i=0$ both compositions for
$i\ne j$ vanish. Consequently
\[ [E_i,F_j]|_{V_e}=\delta_{ij}(D_i-2e_i)\operatorname{id}_{V_e}. \]
When $D_i=0$, the spaces with $e_i>0$ vanish by disconnectedness,
so the same identity holds. The Cartan relations follow from the
weights, since $(\Lambda-\alpha(e))(\alpha_i^\vee)=D_i-2e_i$.

Fix $i$ and all coordinates of $e$ other than $e_i$. We show that
the \emph{$i$-string} of weight spaces obtained by varying $e_i$
has finite length. Suppose $n=e_i>0$ and $0\ne f\in V_e$. Among
the partitions of $n$ for which the diagonal specialization of $f$
at $i$ is nonzero, choose one maximal in dominance order. Such a
partition exists since $(1^n)$ gives $f$ itself. Leave the roots at
all other vertices independent.

Let $a$ be the largest part and $Y$ its coordinate. The orders
against the core and the individual roots at neighboring vertices
contribute at least $(a-1)D_i$ to the degree in $Y$, since
$C_{vi}(a)\le w_{vi}$. For any other part of size $b$, transferring
one or more of its roots to the largest part gives a strictly
larger partition. The corresponding specializations vanish by
maximality, in either order of the two groups. Thus
Lemma~\ref{lem:confluent} gives a factor $(Y-Y')^{2b}$, where
$Y'$ is the coordinate of the other part. The factors for the
different parts and for the neighboring vertices are pairwise
relatively prime. Each of the $a$ roots has degree at most $D_i-1$
before specialization, so
\[ (a-1)D_i+2(n-a)\le a(D_i-1),\qquad n\le 2n-a\le D_i. \]
This bounds the length of the string, and each $V_e$ is finite
dimensional.

The operators $E_i,F_i,\alpha_i^\vee$ therefore give a
finite-dimensional representation of $\mathfrak{sl}_2$ on the sum
of the spaces in each $i$-string. Write $\mathfrak{sl}_2(i)$ for this copy of
$\mathfrak{sl}_2$. For $j\ne i$ regard $F_j$ as a linear map
between two such sums. In the space of linear maps, with
$\mathfrak{sl}_2(i)$ acting by commutators, $F_j$ has weight
$c_{ij}$ and is killed by $\ad E_i$. Finite-dimensional
$\mathfrak{sl}_2$ theory gives $(\ad F_i)^{c_{ij}+1}F_j=0$.
Similarly $E_j$ has weight $-c_{ij}$ and is killed by $\ad F_i$,
so $(\ad E_i)^{c_{ij}+1}E_j=0$. These are the Serre relations.

This proves Theorem~\ref{thm:generalaction}. Indeed, finiteness of
the strings gives integrability. The weight spaces are finite
dimensional and all weights lie in $\Lambda-\sum_i\N\alpha_i$,
so $\cV$ belongs to category $\mathcal O$. As the operators on
$\bigoplus_e V_e$ depend only on the framing sizes, the
inclusions for increasing $C_{vi}(a)$ are equivariant.
The modules and their quotients are completely reducible by
\cite[Theorem~10.7(b)]{Kac}. One may first extend scalars to
$\mathbb C$ here, since the highest-weight spaces are kernels
of maps defined over $\Q$.

Taking $\sigma_{vi}=(k_v^{c_{i(v)i}})$ gives the assertion of
Theorem~\ref{thm:action} for the original quiver. For one
distinguished vertex, Proposition~\ref{prop:framed} identifies the
graded weight multiplicities with the coefficients of $\TT_{\bnu}$.
We denote the resulting module by $V(\bnu)$. At fixed sizes, the
multiplier $M_e$ for $\bnu$ is the product
of the multiplier for $\brho$ and \eqref{eq:framingmap} when
$\brho\le\bnu$. Thus \eqref{eq:framingmap} becomes the inclusion
of the corresponding spaces $V_e$. This completes the proof of
Theorem~\ref{thm:action}.

\subsection{Highest-weight multiplicities}
In $\cK_{\lambda,e}$, before multiplication by $M_e$, strengthen the
singleton cut at each root $y$ of a real vertex to
$\deg_y f\le|\partial\{y\}|-2$. Denote the resulting subspace by
$\cK^\circ_{\lambda,e}$. For a dominant integral weight $\mu$ let
$L(\mu)$ be the irreducible integrable module of highest weight
$\mu$, and write $L(\mu)_\xi$ for its weight space of weight $\xi$.

\begin{corollary}\label{cor:highest}
For $\mu_e=\Lambda-\alpha(e)$ we have
\[ \ch_q\cV=\sum_{\mu_e\ {\rm dominant}}q^{b(G_e)}\Hilb(\cK^\circ_{\lambda,e};q^{-1})\,\ch L(\mu_e). \]
For the quotient in Theorem~\ref{thm:generalaction} the graded
multiplicity of each $L(\mu_e)$ is the difference of the corresponding
graded multiplicities. On each $i$-string and in each degree, the
weight multiplicities of both the module and the quotient form
symmetric unimodal sequences as $e_i$ runs from $0$ to $D_i$.
\end{corollary}
\begin{proof}
The degree of $M_e$ in $y$ equals the increase in the valency of
the vertex corresponding to $y$. Thus multiplication by $M_e$
identifies $\cK^\circ_{\lambda,e}$ with the subspace of $V_e$
annihilated by all $E_i$. Complete reducibility gives the two
multiplicity formulas degree by degree. On restriction to
$\mathfrak{sl}_2(i)$, each simple summand contributes one at
each position of an interval centered at $D_i/2$ and zero elsewhere.
This gives symmetry and unimodality.
\end{proof}

\begin{example}
For $P$ a single vertex without arrows, let $\omega$ be the
fundamental weight of $\mathfrak{sl}_2$. The framings $(2)$ and
$(1,1)$ give graded characters $\ch L(2\omega)$ and
$\ch L(2\omega)+q\,\ch L(0)$, respectively. The quotient is the
trivial module in degree one. More generally, for one distinguished
vertex the degree-zero character is $\ch L(\Lambda)$. This follows
from the specialization in \cite[Theorem~2.1 and (5.1)]{First}
and Mozgovoy's multiplicity theorem \cite[Theorem~1]{MozgovoyWeights}.
\end{example}

\section{Support and exact lowest terms}\label{sec:support}
We continue to assume that the core is nonempty and allow the
general framing partitions of Section~\ref{sec:generaldata}.
The simple reflection at $i$ sends $\Lambda-\alpha(e)$ to
$\Lambda-\alpha(r_i e)$, where
\[ H_i(e)=D_i-2e_i=w_i+\sum_{j\ne i}c_{ij}e_j-2e_i,\qquad r_i e=e+H_i(e)\eps_i. \]
We extend $\Phi_{\lambda,e}$ to $\Z^J$ by zero when $e$ has a
negative coordinate. Then $\Phi_{\lambda,e}=\Phi_{\lambda,r_i e}$
by symmetry of the $i$-strings. Indeed, when the other coordinates
are nonnegative the string is supported on $0\le e_i\le D_i$,
and reflection exchanges $e_i$ with $D_i-e_i$. If another
coordinate is negative, both sides vanish.

Call $a\in\N^J$ \emph{dominant} if $H_i(a)\ge0$ for every $i$,
or equivalently if $\Lambda-\alpha(a)$ is dominant. Starting at
$e\in\N^J$, choose any $i$ with $H_i(e)<0$ and replace $e$ by
$r_i e$. Continue until a negative coordinate appears or the
vector is dominant. While the coordinates remain nonnegative
their sum decreases strictly at every step, so the procedure
terminates.

\subsection{Reaching a dominant weight}
\begin{lemma}\label{lem:reach}
Suppose $a$ is dominant and $G_a$ is connected. For each $0\le b\le a$
there is a path from $b$ to $a$ consisting of steps
$f\mapsto f+\eps_i$ with $H_i(f)>0$.
In particular, $\Phi_{\lambda,b}\le\Phi_{\lambda,a}$ coefficientwise.
\end{lemma}
\begin{proof}
Start at $f=b$. Whenever $f\ne a$, let
$r=\min_{a_j>0}f_j/a_j<1$. For every index $i$ attaining the minimum,
\[ H_i(f)=(1-r)w_i+rH_i(a)+\sum_{j\ne i}c_{ij}(f_j-ra_j)\ge0. \]
If equality held for all minimizing indices, each would have
$w_i=0$ and every neighbor $j\in J$ with $a_j>0$ would attain
the same minimum. No path in $G_a$ could then join an occurrence
of a minimizing index to the core, contrary to connectedness.
Choose a minimizing $i$ with $H_i(f)>0$. As $f_i<a_i$, we may
add $\eps_i$ and repeat until we reach $a$. At each step the
lowering operator $F_i$ is injective on $V_f$, since the coroot
weight $H_i(f)$ is positive and each $i$-string is finite
dimensional. The operators preserve the grading, which proves
the coefficientwise inequality.
\end{proof}

\begin{lemma}\label{lem:thinpositive}
Let $a\in\N^J$ and set $b_i=\min(1,a_i)$. If $G_a$ is connected
and has at least two types, then $\Phi_{\lambda,b}(0)>0$.
The same holds if $G_a$ has a single vertex.
\end{lemma}
\begin{proof}
Keeping just one occurrence at each occupied real vertex preserves
connectedness, since the occurrences at that vertex have the same
neighbors. Thus $G_b$ is connected. If there are at least two types,
the graph on types is connected and any adjacent types give a
complete bipartite graph on their occurrences. The edges between
different types therefore contain a spanning tree $T$ of $G_b$.

All $b_i\le1$, so the diagonal conditions are vacuous. Average the
product of the differences for $E(G_b)\setminus T$ over the
permutations of equal types. This gives an element of
$\cK_{\lambda,b}$ of degree $b(G_b)$. To see that it is nonzero,
assign distinct real values to the variables, using disjoint ordered
intervals for the different types. Orient the differences between
types to be positive in this order. Between two vertices of the
same type the product includes all parallel edges, with even
multiplicity. Thus every summand in the average is positive at
these values. For a single vertex the constant polynomial $1$
suffices.
\end{proof}

\subsection{One repeated type}
\begin{lemma}\label{lem:exception}
Suppose $G_0$ consists of $s\ge2$ copies of a single type $(i,k)$
with $g_i>1$. Then $\Phi_{\lambda,0}$ has lowest term $q$.
\end{lemma}
\begin{proof}
Write $G=G_0$ and label its variables $x_1,\ldots,x_s$. Each pair
of vertices is joined by $2k(g_i-1)\ge2$ edges, so the full edge
product $D_G$ is symmetric. For a homogeneous
$f\in\cK_{\lambda,0}$ of degree $b(G)$ the rational function
$R=f/D_G$ is symmetric and is a linear combination of tree
fractions. Its poles on the diagonals $x_u=x_v$ are at most simple.
The restriction of $(x_u-x_v)R$ to this diagonal changes sign when
we interchange the two variables and is therefore zero. Hence $R$
is a polynomial of degree $1-s<0$ and must vanish.

Now take $f$ of degree $b(G)-1$. In this degree the central space
is spanned by products whose connected complements have $s$ edges.
Such a complement contains just one cycle, possibly a double edge.
Thus $R=f/D_G$ has poles of order at most two.
Such a fraction is determined by the restriction of $(x_1-x_2)^2R$
to $x_1=x_2$. Indeed, if the restriction vanishes, symmetry rules
out every double pole, and the argument above rules out simple
poles. The remaining polynomial has degree $-s$ and is zero.

Only complements with a double edge between $1$ and $2$ contribute
to this restriction. Deleting the two edges and identifying the two
vertices gives a tree. The resulting sum of tree fractions is
symmetric in $x_3,\ldots,x_s$. Its only possible poles are therefore
simple poles at $x_j=x_1$ for $j\ge3$. By homogeneity of degree
$2-s$ it is a scalar multiple of $\prod_{j=3}^s(x_1-x_j)^{-1}$.

To obtain a nonzero restriction, symmetrize the fraction
$(x_1-x_2)^{-2}\prod_{j=3}^s(x_1-x_j)^{-1}$. Its denominator is
the edge product of a connected spanning subgraph of $G$, so
multiplication of the symmetrization by $D_G$ gives an element of
$\cK_{\lambda,0}$. Each permutation preserving $\{1,2\}$ contributes
the same nonzero fraction to the restriction, and all others give
zero. Thus the space of restrictions has dimension one.
\end{proof}

\begin{theorem}[Reflection test]\label{thm:test}
If the reduction of $e$ produces a negative coordinate, then
$\Phi_{\lambda,e}=0$. If it reaches a dominant vector $a$, then
$\Phi_{\lambda,e}\ne0$ if and only if $G_a$ is connected.
In the connected case $\Phi_{\lambda,e}(0)>0$ unless $a=0$ and
$G_0$ is as in Lemma~\ref{lem:exception}. In that case the
lowest term is $q$.
\end{theorem}
\begin{proof}
Each reflection preserves the polynomial, and a disconnected
graph gives the zero space. Suppose $G_a$ is connected. If it has
at least two types or consists of a single vertex, apply
Lemma~\ref{lem:thinpositive} to $b_i=\min(1,a_i)$ and then
Lemma~\ref{lem:reach} to pass from $b$ to $a$. Otherwise, $G_a$
has a single type and at least two vertices. Since the core is
nonempty, $a=0$. Connectedness forces $g_i>1$ at the unique
occupied vertex $i$ of $Q$, and Lemma~\ref{lem:exception} applies.
\end{proof}

\subsection{Comparison with a loopless quiver}
For the general framing partitions we form $Q^\flat_\lambda$ as
in the introduction, using $w_{vi}$ arrows from the new vertex $v$
to $i$. Let $H=\prod_p\mathfrak S_{n_p}$ act by permuting the
new vertices of equal type. This preserves the underlying graph
and acts on the positive part $\nn^+_{Q^\flat_\lambda}$ of the
Kac--Moody algebra by permuting the corresponding Chevalley
generators.

\begin{proof}[Proof of Theorem~\ref{thm:support}]
In the common polynomial space of Section~\ref{sec:action}, replace
each framing partition by $(1^{w_{vi}})$ and drop the requirement
of $H$-invariance. The result is the graph space of $Q^\flat_\lambda$
in dimension $(\mathbf1,e)$. Indeed, each new vertex $v$ has
dimension one and requires vanishing to order $w_{vi}(a-1)$ when
$a$ roots at $i$ coincide with its variable, as in \eqref{eq:cap}.
There is no vanishing condition between two new vertices.
Multiplication by $M_e$ and Theorem~\ref{thm:graph} give the upper bound.

In fact we obtain an inclusion of graded $\g_P$-modules.
To apply Theorem~\ref{thm:generalaction} to the target, add one
loop at each new vertex and use its type of length one. The core
types are now distinct. Neither the graph space nor the normalized
grading changes, and the operators in the common space commute
with the permutations in $H$.

Both constructions have the same $H_i(e)$. Their graphs are
connected for exactly the same $e$, since $w_{vi}>0$ precisely
when $\ell(\sigma_{vi})>0$. Theorem~\ref{thm:test} therefore gives
simultaneous vanishing of the two polynomials. Since the target
has distinct core types, its polynomial is nonzero exactly when
its constant term is positive. By Theorem~\ref{thm:graph} applied
to the loopless quiver this constant term is the root multiplicity
in dimension $(\mathbf1,e)$, understood as zero for a nonroot.
This recovers Kac's root criterion in these dimensions
\cite[Appendix, Theorem~$1'$]{KacGraphsI}.

If the core is as in Lemma~\ref{lem:exception} and a sequence of
reflections takes $e$ to zero, then $\Phi_{\lambda,e}=\Phi_{\lambda,0}$
has lowest term $q$. Conversely, if a nonzero $\Phi_{\lambda,e}$
has zero constant term, Theorem~\ref{thm:test} produces such a
sequence and identifies the core. Multiplying by $q^{\beta_\lambda}$
gives the stated valuation and leading coefficient.
\end{proof}

In normalized degree zero the image is the full $H$-invariant
subspace of the target. Write $(\nn^+_{Q^\flat_\lambda})_{(\mathbf1,e)}$
for the root space in dimension $(\mathbf1,e)$. Then
\begin{equation}\label{eq:invariant}
 \Phi_{\lambda,e}(0)=\dim\big((\nn^+_{Q^\flat_\lambda})_{(\mathbf1,e)}^H\big).
\end{equation}
Indeed, dividing by the full edge product in the target cancels
$M_e$ up to sign. In degree zero the resulting tree fractions have
the same pole bounds in both spaces by Section~\ref{sec:bottom},
since these bounds depend only on the framing sizes. The denominator
is $H$-invariant with the orientations by type used there, because
edge multiplicities within a type are even. Thus the only additional
condition on the source is $H$-invariance. Formula
\eqref{eq:invariant} follows by equivariance of the residue pairing
and the compatibility of invariants with duality in characteristic
zero.

\begin{corollary}\label{cor:alllabels}
Suppose $d_I\ne0$ and $A_{Q,d}\ne0$ for the original quiver.
Every reduction reaches the same dominant vector $a$, independently
of the label and of the choices of reflecting vertices.
If at least two vertices of $Q$ have positive dimension in $(d_I,a)$,
then $A_{Q,\lambda,e}$ is nonzero of valuation $\beta_\lambda$ for
every label. In particular, we have the coefficientwise bound
\[ q^{-\nu_Q(d)}A_{Q,d}(q)\ge\prod_{\substack{i\in I\\d_i>0}}\left(\sum_{\rho\vdash d_i}q^{\ell(\rho)-1}\right). \]
Every degree from $\nu_Q(d)$ through
$\nu_Q(d)+\sum_{i\in I,\,d_i>0}(d_i-1)$ therefore occurs.

If just one vertex has positive dimension in $(d_I,a)$, it is
imaginary. With one loop only the one-part partition occurs, with
valuation $\beta_\lambda$. With two or more loops every partition
occurs. Its valuation is $\beta_\lambda$ except for the rectangular
partitions $(k^s)$ with $s\ge2$, for which it is $\beta_\lambda+1$.
\end{corollary}
\begin{proof}
The integers $w_j$ are independent of the label, so all labels
admit the same reductions. By \eqref{eq:collapse} some label occurs.
For this label no reduction can produce a negative coordinate.
Each reduction therefore reaches a dominant vector $a$, and $G_a$
is connected for this label. Since each Weyl orbit contains at
most one dominant weight \cite[Proposition~3.12]{Kac}, the weight
$\Lambda-\alpha(a)$ is independent of the choices. The simple
roots are linearly independent, so $a$ is unique.

If at least two vertices are occupied in $(d_I,a)$, then $G_a$ is
connected exactly when the subgraph of $Q$ on the occupied vertices
is connected.
Indeed, each adjacent pair gives a complete bipartite graph on its
occurrences. Thus Theorem~\ref{thm:test} gives a positive constant
term for every normalized polynomial. Summing the lower bounds
gives the inequality, since
$\beta_\lambda-\nu_Q(d)=\sum_{i\in I,\,d_i>0}(\ell(\lambda_i)-1)$.
For $d_i>0$ every length from $1$ to $d_i$ occurs among the
partitions of $d_i$, which gives the asserted interval of degrees.

If only one vertex is occupied, then $a=0$. With one loop there are
no edges between distinct core vertices. With two or more loops the
core is connected, and all its vertices have the same type exactly
when all parts are equal. The result follows from Theorem~\ref{thm:test}.
\end{proof}

\begin{example}
Join a vertex with two loops to a real vertex by one arrow and take
dimensions $(2,2)$. Reflection at the real vertex takes $2$ to $0$.
The partitions $(2)$ and $(1,1)$ contribute $q^3$ and $q^5$,
respectively, as in Example~\ref{ex:lift}. If we remove one loop,
the contribution of $(1,1)$ vanishes even though its occurrence
graph before reflection is still connected.
\end{example}

\begin{corollary}\label{cor:connected}
Suppose the core graph $G_0$ is nonempty and connected. Then
\[ \Phi_{\lambda,e}(q)\ge\Phi_{\lambda,0}(q)\dim L(\Lambda)_{\Lambda-\alpha(e)},\qquad \Phi_{\lambda,e}\ne0\ \Longleftrightarrow\ \Lambda-\alpha(e)\in\wt L(\Lambda), \]
where the inequality is coefficientwise and $\wt L(\Lambda)$
denotes the set of weights of $L(\Lambda)$.
\end{corollary}
\begin{proof}
Every vector of weight $\Lambda$ is annihilated by all $E_i$.
Complete reducibility gives the inequality, and
$\Phi_{\lambda,0}\ne0$ since the constants belong to $\cK_{\lambda,0}$.
Conversely, suppose $\Phi_{\lambda,e}\ne0$ and reduce $e$ to a
dominant vector $a$. By Theorem~\ref{thm:test} the graph $G_a$ is
connected. Along the path from zero to $a$ in Lemma~\ref{lem:reach},
each lowering operator is also injective on the corresponding weight
space of $L(\Lambda)$, since its coroot weight is positive.
Hence $\Lambda-\alpha(a)$ is a weight of $L(\Lambda)$. Weyl
invariance of the weights gives the same conclusion for
$\Lambda-\alpha(e)$.
\end{proof}

This extends the finite-type support description of
\cite[Corollary~5.2]{First} to arbitrary $P$ and to individual labels.

\section{The polynomial realization}\label{sec:image}
We return to the framing partitions $\sigma_{(i,k),j}=(k^{c_{ij}})$
of $Q$ and fix $d\ne0$. For a label $\lambda\in\mathcal D(d)$
of content $\gamma$, we will recover $\cK_\gamma$ from the layer
$\cL_\lambda$. The main step is to find a common divisor of
$\Spec_\lambda E$ for classes $E$ whose evaluations vanish at
all labels strictly dominating $\lambda$. After division, the
translation bounds become the cut inequalities for $G_\gamma$.
The remaining divisibility conditions specialize to the wheel
conditions of \eqref{eq:W}.

\subsection{The full equivariant image}
The \emph{double} $\overline Q$ of $Q$ is obtained by adjoining
a reverse arrow $\alpha^*$ for each $\alpha\in Q_1$. The tripled
quiver $\widetilde Q$ has one further loop $\varpi_i$ at each
vertex $i$. Its \emph{canonical potential} is the cyclic class of
$\widetilde W=(\sum_i\varpi_i)\sum_{\alpha\in Q_1}[\alpha,\alpha^*]$,
where the brackets are commutators in the path algebra.

Let $T=(\mathbb C^*)^r$ with $r=1+|Q_1|$. Choose a basis
$\hbar,(u_\alpha)_{\alpha\in Q_1}$ of its character lattice and
identify these characters with their first Chern classes in
$R=H^*(BT,\Q)$, the cohomology of the classifying space of $T$.
We let $T$ scale $\alpha$, $\alpha^*$ and $\varpi_i$ with weights
$-u_\alpha$, $u_\alpha-\hbar$ and $\hbar$, respectively.
Every term of $\widetilde W$ has weight zero. The independence
of the characters in our basis gives the genericity conditions
of \cite[\S2.2, (27)--(29)]{JN}. In particular $\hbar\ne0$ and
$u_\alpha\notin\Z\hbar$ for every loop $\alpha$.

Let $\g^T_d$ denote the component of dimension vector $d$ in the
$T$-equivariant BPS Lie algebra of $(\widetilde Q,\widetilde W)$,
using the cohomology of the shifted BPS sheaf
$\mathrm{BPS}[-1]$ as in \cite[\S3.7]{JN}.
We use the full BPS Lie algebra, with no nilpotency condition
on the $\varpi_i$. The map from the cohomological Hall algebra
of $(\widetilde Q,\widetilde W)$ to that of $\widetilde Q$ with
zero potential is injective over $\Q$ by \cite[Theorem~3.5]{JN}.
In the shuffle realization of the target, it identifies $\g^T_d$
with a space of polynomials in the Chern roots $\xi_{i,s}$,
\[ \E_d\subseteq R[\xi_{i,s}\mid i\in Q_0,\ 1\le s\le d_i]^{\prod_i\mathfrak S_{d_i}}. \]
We give each Chern root and each equivariant parameter polynomial
degree one.

Jindal and Negu\c{t} characterize $\E_d$ by two conditions
\cite[Theorem~3.17]{JN}. The first concerns translations.
Partition the Chern roots into $k$ nonempty groups, and let
$d^a_i$ count the roots of color $i$ in group $a$. For a
polynomial $E$ in the ambient ring, write $E_{\mathbf y}$ for
the polynomial obtained by adding $y_a$ to all roots in group
$a$, with $\mathbf y=(y_1,\ldots,y_k)$ independent.
Using the symmetric form
$(v,w)'=-\sum_{\alpha:i\to j\text{ in }Q}(v_iw_j+v_jw_i)$,
the first condition is
\begin{equation}\label{eq:perverse}
 \deg_{\mathbf y} E_{\mathbf y}
 \le \left\lfloor\frac{1-k}{2}-\sum_{a<b}(d^a,d^b)'\right\rfloor
\end{equation}
for every such partition, where the degree is total in $\mathbf y$.

For the second condition, choose a tuple $\pi=(\lambda,\tau)$
of partitions at all vertices, with $\pi_i\vdash d_i$. Write
$n_{i,a}=\pi_{i,a}$ and let $\Spec_\pi$ place the roots at $i$
on strings of lengths $n_{i,a}$ with initial values $x_{i,a}$
and common difference $\hbar$. For positive integers $m,n$ and $c\in\Z$, define
\begin{align}
 \chi_{m,n}(c)&=\max\{0,\min(m,n,c+m-1,n-c)\},\label{eq:chi}\\
 \mathcal B_\pi&=\prod_{\alpha:i\to j\text{ in }Q}\ \prod_{a,b}\ \prod_{c\in\Z}
 (x_{j,b}-x_{i,a}+c\hbar-u_\alpha)^{\chi_{n_{i,a},n_{j,b}}(c)}.\label{eq:wheel-factor}
\end{align}
Here $a,b$ index the parts at $i,j$, respectively. For a loop
we take all ordered pairs, including each part paired with itself.
Only finitely many $c$ give nonzero exponents. The
\emph{equivariant wheel condition} is
\begin{equation}\label{eq:wheel}
 \hbar^{|d|-1}\mathcal B_\pi\mid\Spec_\pi E\qquad\text{in }R[x_{i,a}]
\end{equation}
for every $\pi$.

Let $\mathcal U_d$ consist of the polynomials in the ambient ring
satisfying \eqref{eq:wheel} and the translation bounds
\eqref{eq:perverse} for $k=1,2$. These two bounds have a simple
graph interpretation. Form the graph on the individual roots with
$c_{ij}$ edges between roots of distinct colors $i,j$ and $2g_i$
edges between distinct roots of color $i$. For $k=1$ the bound
says that $E$ is invariant under simultaneous translation.
Under this assumption, the total degree for $k=2$ is the degree
in the difference $y_1-y_2$, and the bound is the size of the
cut minus one. Lemma~\ref{lem:cut}, applied coefficientwise in the
parameters, identifies these two conditions with membership in
the central zonotopal space of the graph over $R$. In particular
\eqref{eq:blockcut} implies \eqref{eq:perverse} for all $k$.
In constructing the layers we use only $\E_d\subseteq\mathcal U_d$.
The character calculation in Section~\ref{sec:filtration} will
also give the converse.

\subsection{Cohomological and polynomial degrees}
\label{sec:polynomial-grading}
Write $S_Q(d)=\sum_{\alpha:i\to j\text{ in }Q}d_i d_j$.

\begin{lemma}\label{lem:full-image-grading}
A homogeneous polynomial of degree $D$ in $\E_d$ represents a
class of cohomological degree $2D-2S_Q(d)$. The Hilbert series
over $\Q$ in polynomial degree is
\begin{equation}\label{eq:Ehilb}
 \Hilb(\E_d;t)=\frac{t^{S_Q(d)}A_{Q,d}(t^{-1})}{(1-t)^r}.
\end{equation}
\end{lemma}
\begin{proof}
Let $X_d=\operatorname{Rep}_d(\widetilde Q)$ be the representation
space and $G_d=\prod_i\mathrm{GL}_{d_i}$ the group of changes of
basis. Each arrow $\alpha:i\to j$ of $Q$ together with $\alpha^*$
contributes $2d_i d_j$ to $\dim X_d$. At each vertex $i$ the loop
$\varpi_i$ contributes $d_i^2$, which cancels $\dim\mathrm{GL}_{d_i}$
in the dimension of the quotient stack. Thus $[X_d/G_d]$ has
dimension $2S_Q(d)$. This dimension gives the shift of the virtual
constant complex, also in the $T$-equivariant setting
\cite[\S3.4, (34)]{JNperv}. Since $X_d$ contracts equivariantly
to the origin, the target of the map for zero potential in
cohomological degree $m$ is
\[ H^m_{T\times G_d}(X_d,\Q[2S_Q(d)])=H^{m+2S_Q(d)}(B(T\times G_d),\Q). \]
By the splitting principle the cohomology of $B(T\times G_d)$
is the ambient polynomial ring above, with every variable in
cohomological degree two.

The map to this target preserves cohomological degree. Indeed,
in \cite[\S3.11, (58)--(60)]{JNperv} the first map is from
vanishing cycles to the restriction of the virtual constant
complex to the zero fiber of $\operatorname{Tr}(\widetilde W)$.
On cohomology we then invert the restriction from $X_d$ to this
fiber. The trace is homogeneous of degree three, so dilation
contracts both spaces equivariantly to the origin and the
restriction is an isomorphism. Both maps have degree zero.
Consequently $m=2D-2S_Q(d)$ on $\E_d$.

Let $\g_d^m$ denote ordinary BPS cohomology in dimension vector
$d$ and cohomological degree $m$. It vanishes in odd degrees and
$\dim\g_d^{-2k}=[q^k]A_{Q,d}(q)$
\cite[Proposition~8.4 and (9.5)]{DHS}.
Our torus acts by opposite scalings on each pair $\alpha,\alpha^*$
together with a common scaling of the cotangent fibers of weight
$-\hbar$ and its inverse on the $\varpi_i$. Thus the equivariant
comparison of \cite[\S\S11.4--11.5, Corollary~11.10]{DHS} applies.
Passing to equivariant cohomology multiplies the series in $t^{m/2}$
by the Hilbert series $(1-t)^{-r}$ of $R$, as in
\cite[\S3.10, (122)]{JN}. Replacing $m/2$ by $D=m/2+S_Q(d)$
proves \eqref{eq:Ehilb}.
\end{proof}

\begin{remark}\label{rem:grading}
The factor converting the series in $t^{m/2}$ to the series in
polynomial degree is $t^{S_Q(d)}=t^{-(d,d)'/2}$. Formula~(121)
of \cite[\S3.10]{JN} gives $t^{(d,d)'}$. One can check the shift
on the Jordan quiver in dimension one. Here $A_{Q,1}(q)=q$ and
$\E_1=R$, so the shift must take $t^{-1}$ to $1$. Imposing
nilpotency on the $\varpi_i$ gives the image $\hbar\E_d$
by \cite[Proposition~3.14]{JN} and increases polynomial degree by one.
\end{remark}

\subsection{The divisor of a partial evaluation}
Order $\mathcal D(d)$ so that $\mu$ precedes $\lambda$ whenever
$\mu>\lambda$ in dominance order. For a label $\lambda$ of content
$\gamma$, let $F^-$ be the common kernel in $\E_d$ of the evaluations
preceding $\Spec_\lambda$. Denote the corresponding successive
quotient by $B_\gamma=F^-/(F^-\cap\ker\Spec_\lambda)$.
For now this definition uses the chosen order. The last evaluation,
at the label consisting entirely of parts of size one, merely
renames the roots. Thus the common kernel of all evaluations is zero.

Complete $\lambda$ to a tuple $\widehat\lambda$ by taking $(1^{e_j})$
at every $j\in J$. Then $\Spec_{\widehat\lambda}=\Spec_\lambda$
up to renaming the free roots. Consider two strings of the same
color in $I$, of lengths $a\ge b$ and initial values $x,y$,
respectively. Their \emph{merging factor}
\cite[Lemma~5.38]{MW} is
\[ G_{a,b}(y-x)=\prod_{l=1}^{b}(y-x+l\hbar)(y-x-(a-b+l)\hbar). \]
Let $G_\lambda^{\rm merge}$ be the product over all such unordered
pairs of distinct strings. This is well defined since $G_{a,a}$
is even. Our common divisor is
\begin{equation}\label{eq:D}
 D_\lambda=\hbar^{|d|-1}\mathcal B_{\widehat\lambda}G_\lambda^{\rm merge}.
\end{equation}
We suppress its dependence on $e$ when the dimension vector is clear.

For a tuple $\tau$ at the real vertices, let $\Delta_\tau^\hbar$
place the free roots on strings of lengths $\tau_{j,a}$ with
initial values $Y_{j,a}$. Choose the ordering so that
$\Delta_\tau^\hbar\Spec_\lambda=\Spec_{(\lambda,\tau)}$ and define
\begin{equation}\label{eq:residual}
 P_\tau^R=\frac{\mathcal B_{(\lambda,\tau)}}
                {\Delta_\tau^\hbar\mathcal B_{\widehat\lambda}}.
\end{equation}
The denominator is nonzero since each factor in
\eqref{eq:wheel-factor} involves an arrow parameter independent
of the string variables and $\hbar$.

We compute the quotient one arrow at a time. For an arrow joining
$I$ to $J$ we may orient it toward $J$. Indeed, reversing the arrow
and replacing $u_\alpha$ by $\hbar-u_\alpha$ changes each wheel
product only by a sign, since $\chi_{b,a}(1-c)=\chi_{a,b}(c)$.
For a string of length $k$ at the tail and one of length $b$ at
the head, the exponent at shift $c$ in the quotient is
\begin{equation}\label{eq:residual-exp}
 \chi_{k,b}(c)-\sum_{s=0}^{b-1}\chi_{k,1}(c-s)
 =\mathbf1_{\{1\le c\le b-k\}},
\end{equation}
where $\mathbf1$ denotes the indicator. The sum counts the integers
in $[0,b-1]\cap[c,c+k-2]$, so it equals
$\max\{0,\min(k-1,b,c+k-1,b-c)\}$. Replacing $k-1$ by $k$ in the
first entry of the minimum gives $\chi_{k,b}(c)$ by \eqref{eq:chi}.
The value increases by one precisely when $1\le c\le b-k$.

For an arrow in $P=Q|_J$ the denominator contributes no factors
since $\chi_{1,1}=0$. For any $a,b\ge1$ we have
\begin{equation}\label{eq:chisum}
 \sum_{c\in\Z}\chi_{a,b}(c)=\sum_{l=1}^{\min(a,b)}(a+b-2l)=ab-\min(a,b).
\end{equation}
Indeed, for $1\le l\le\min(a,b)$ the inequality
$\chi_{a,b}(c)\ge l$ holds precisely for $l-a+1\le c\le b-l$.
The factors for arrows internal to $I$ cancel in \eqref{eq:residual}.
It follows from \eqref{eq:residual-exp} and \eqref{eq:chisum}
that $P_\tau^R$ is a polynomial whose highest homogeneous part
in the initial values of the strings is $\pm P_\tau$.

We identify the initial values of strings at $I$ with the core
variables $x_v$ and the free roots at $J$ with the variables
$y_{j,a}$ of Section~\ref{sec:marked}. Define
\[ \cK_\gamma^R=\{f\in R\otimes_\Q\Psp(G_\gamma)^{H_\gamma}\colon P_\tau^R\mid\Delta_\tau^\hbar f\text{ for every }\tau\}. \]
In addition to the total grading we use the increasing filtration
by \emph{root degree}, the degree in the $x_v$ and $y_{j,a}$ alone.
We write $\gr_{\rm rt}$ for the associated graded module.

\begin{proposition}\label{prop:upper}
We have $\deg D_\lambda=S_Q(d)-L_\gamma-1$. The \emph{divided
evaluation} and the map taking the highest part in root degree give
graded $R$-linear injections
\begin{align}
 B_\gamma&\longrightarrow\cK_\gamma^R\sh{\deg D_\lambda},
      \qquad [E]\longmapsto \Spec_\lambda E/D_\lambda,
      \label{eq:target}\\
 \gr_{\rm rt}\cK_\gamma^R&\longrightarrow R\otimes_\Q\cK_\gamma.
      \label{eq:leading}
\end{align}
\end{proposition}
\begin{proof}
Let $E\in F^-$. Consider the two strings of lengths $a\ge b$
above, and fix $1\le l\le b$. If $y=x-l\hbar$ or
$y=x+(a-b+l)\hbar$, their union and intersection are strings of
lengths $a+l$ and $b-l$, respectively, with the intersection
empty when $l=b$. Taken together they give the original multiset
of roots. Replacing $a,b$ by $a+l,b-l$, omitting a zero part
and reordering gives a strictly larger partition in dominance
order. Thus $\Spec_\lambda E$ vanishes on each of these hyperplanes.
The linear forms defining them are pairwise nonassociate primes
since $\hbar$ is an indeterminate. They are relatively prime to
$\hbar$ and to the wheel factors, which involve arrow parameters.
By \eqref{eq:wheel}, $D_\lambda$ therefore divides $\Spec_\lambda E$.
The quotient $f$ is invariant under $H_\gamma$ and under simultaneous
translation since both the numerator and the divisor are invariant.

Translate the initial values on one side of a nontrivial cut of
$G_\gamma$, treating a free root as a string of length one.
Let $v,w$ be the dimension vectors counting the original roots
on the two sides. By \eqref{eq:perverse} the translation degree
of $\Spec_\lambda E$ is at most $-(v,w)'-1$. For two strings of
lengths $a,b$ on opposite sides, an arrow between distinct colors
contributes $ab$ to $-(v,w)'$ and $ab-\min(a,b)$ to the
translation degree of $\mathcal B_{\widehat\lambda}$ by
\eqref{eq:chisum}. Thus each such arrow contributes $\min(a,b)$
to the bound after division. For two strings of the same color
$i\in I$, each loop contributes in both orders, and the merging
factor has translation degree $2\min(a,b)$. The net contribution
is $2(g_i-1)\min(a,b)$. Two free roots of the same color contribute
nothing. We obtain precisely the size of the cut in $G_\gamma$
minus one, so $f\in R\otimes_\Q\Psp(G_\gamma)$ by Lemma~\ref{lem:cut}.

Applying $\Delta_\tau^\hbar$ to $D_\lambda f=\Spec_\lambda E$
and canceling the common factors in \eqref{eq:wheel} gives
$P_\tau^R\mid G_\lambda^{\rm merge}\Delta_\tau^\hbar f$
by \eqref{eq:residual}. Each linear factor of $P_\tau^R$ involves
an arrow parameter and hence is relatively prime to
$G_\lambda^{\rm merge}$. Thus $P_\tau^R\mid\Delta_\tau^\hbar f$.
This proves that \eqref{eq:target} is well defined. Its injectivity
follows from the definition of $B_\gamma$.

Now let $f\in\cK_\gamma^R$ have root degree $m$ and write $f_m$
for its homogeneous part of root degree $m$. In $\Delta_\tau^\hbar f$
the part of root degree $m$ is $\Delta_\tau f_m$, since the
translations by multiples of $\hbar$ contribute only in lower
root degrees. If nonzero, this part is divisible by the highest
part of $P_\tau^R$. In either case $P_\tau\mid\Delta_\tau f_m$.
Expanding $f_m$ in the parameters, we see that every coefficient
belongs to $\cK_\gamma$. The kernel of the map taking
the degree-$m$ part on the $m$th filtration subspace is precisely
the preceding subspace. This gives \eqref{eq:leading}.

Finally, \eqref{eq:chisum} gives
\[ S_Q(d)-\deg\mathcal B_{\widehat\lambda}=\sum_{i\in I}g_i d_i+M_\gamma+\deg G_\lambda^{\rm merge}. \]
Indeed, pairing a string of length $a$ with itself at a loop
contributes $a$, giving the first term. For distinct strings of
color $i\in I$ the contribution $2g_i\min(a,b)$ is their edge
multiplicity plus the degree of their merging factor. Pairs of
different colors contribute their edge multiplicities. Subtracting
$|d|-1+\deg G_\lambda^{\rm merge}$ now gives
$S_Q(d)-\deg D_\lambda=L_\gamma+1$ by \eqref{eq:L}.
\end{proof}

\section{The BPS layers and the bracket}\label{sec:filtration}
\subsection{From the character to the image}
For any order as in Section~\ref{sec:image},
Lemma~\ref{lem:full-image-grading} and Proposition~\ref{prop:upper}
give the coefficientwise bound
\begin{equation}\label{eq:bpsbound}
 \frac{t^{S_Q(d)} A_{Q,d}(t^{-1})}{(1-t)^r}
  =\sum_{\dvec(\gamma)=d}\Hilb(B_\gamma;t)
  \ \le\ \sum_{\dvec(\gamma)=d}
   \frac{t^{S_Q(d)-L_\gamma-1} K_\gamma(t)}{(1-t)^r}.
\end{equation}
Indeed, the root degree on $\cK_\gamma^R$ is bounded since
$\Psp(G_\gamma)$ is finite dimensional. Passing to the associated
graded module therefore preserves the Hilbert series in total
degree. By \eqref{eq:collapse} and \eqref{eq:character} the two
sides of \eqref{eq:bpsbound} agree. This equality determines the
image of each evaluation over $R$.

\begin{proof}[Proof of the filtration in Theorem~\ref{thm:main}]
Subtract the middle expression in \eqref{eq:bpsbound} from the
last. The difference is the sum of the Hilbert series of the
cokernels of \eqref{eq:target} and \eqref{eq:leading}, with the
latter shifted by $\deg D_\lambda$.
Each series has nonnegative coefficients. Thus both maps are
isomorphisms for every label and every choice of order. In particular,
\[ B_\gamma\simeq\cK_\gamma^R\sh{S_Q(d)-L_\gamma-1},\qquad \gr_{\rm rt}\cK_\gamma^R\simeq R\otimes_\Q\cK_\gamma. \]
Choose a homogeneous $\Q$-basis of $\cK_\gamma$ and lift its
elements to $\cK_\gamma^R$ in the same total degrees with the
prescribed highest parts in root degree. These highest parts
form an $R$-basis of the associated graded module. Induction on
root degree shows that the lifts span $\cK_\gamma^R$ over $R$,
and taking the terms of highest root degree in any relation
proves independence. Each term of lower root degree in a lift
has positive degree in the parameters. Thus setting the parameters
to zero induces an isomorphism
\[ \cK_\gamma^R/R_+\cK_\gamma^R\ \xrightarrow{\ \sim\ }\ \cK_\gamma, \]
where $R_+=(\hbar,(u_\alpha)_{\alpha\in Q_1})$. Here we specialize
the parameters after dividing by $D_\lambda$ in \eqref{eq:target}.
Example~\ref{ex:lift} illustrates the importance of this order.

For a downset $U$ we may evaluate all labels outside $U$ first,
since its complement is closed upward. The remaining evaluations
filter $\cF_U$ with successive quotients indexed by $U$. For
$U\subseteq V$ we may likewise evaluate the complement of $V$
first and $V\setminus U$ next. This filters $\cF_V/\cF_U$ with
graded free quotients. The corresponding short exact sequences
split as graded $R$-modules, so $\cF_V/\cF_U$ is graded free.

For arbitrary downsets $U,V$, the definition gives
$\cF_U\cap\cF_V=\cF_{U\cap V}$ and
$\cF_U+\cF_V\subseteq\cF_{U\cup V}$. The Hilbert series of
$\cF_U$ is the sum of the series for its labels. The dimension
formula for a sum of subspaces thus gives equality in the latter
inclusion in every degree. The exact sequence
\[ 0\longrightarrow\cF_{U\cap V}\longrightarrow\cF_U\oplus\cF_V\longrightarrow\cF_{U\cup V}\longrightarrow0 \]
splits, as does the inclusion of each $\cF_U$ in $\E_d$. Hence
both identities hold after arbitrary base change.

Evaluate the complement of the principal downset $\le\lambda$
first and then $\lambda$ itself. This gives $B_\gamma=\cL_\lambda$,
with the isomorphism \eqref{eq:target} induced by the single map
$E\mapsto\Spec_\lambda E/D_\lambda$ on $\cF_{\le\lambda}$.
In particular, the map on $\cL_\lambda$ is independent of the order.

Finally, equivariant restriction identifies $\E_d/R_+\E_d$ with
ordinary BPS cohomology \cite[\S11.5]{DHS}. The equivariant spectral
sequence has $E_2^{p,m}=H^p(BT,\Q)\otimes\g_d^m$. Since it is
concentrated in even total degrees, it degenerates at $E_2$. Thus the
edge map is surjective and factors through $\E_d/R_+\E_d$.
Freeness and \eqref{eq:Ehilb} give equality of the graded
dimensions after reduction. A homogeneous polynomial of degree
$l$ in $\cK_\gamma$ comes from total degree
$l+S_Q(d)-L_\gamma-1$ in the layer. Its Kac degree is therefore
$L_\gamma+1-l$, giving the asserted character by
\eqref{eq:character}.
\end{proof}

We can now deduce the converse inclusion $\mathcal U_d\subseteq\E_d$
in \cite[Theorem~3.17]{JN} from the character calculation.

\begin{corollary}\label{cor:suffices}
A polynomial in the ambient invariant ring belongs to $\E_d$ if
it satisfies the translation bounds for $k=1,2$ and all equivariant
wheel conditions. Thus $\E_d=\mathcal U_d$.
\end{corollary}
\begin{proof}
The proof of Proposition~\ref{prop:upper} uses only the defining
conditions of $\mathcal U_d$. Applying the same evaluations to
$\mathcal U_d$ bounds its Hilbert series by the right side of
\eqref{eq:bpsbound}. This is the Hilbert series of its subspace
$\E_d$, so the two spaces coincide.
\end{proof}

\begin{example}\label{ex:lift}
Take one vertex with two loops and $d=2$. For $z=\xi_2-\xi_1$,
where $\xi_1,\xi_2$ are the two Chern roots, consider
\[ E_{(2)}=\hbar\prod_{\alpha=1}^2u_\alpha(u_\alpha-\hbar),\qquad E_{(1,1)}=\hbar(z^2-\hbar^2). \]
Both polynomials are translation invariant, have degree at most
three in $z$ and are divisible by $\hbar$. At $z=\hbar$ the
first equals $D_{(2)}$ and the second vanishes. Thus both belong
to $\E_2$ by Corollary~\ref{cor:suffices}. Since
$D_{(1,1)}=E_{(1,1)}$, each represents $1$ under divided evaluation
in its own layer. Both representatives vanish if we set the
parameters to zero in the ambient ring. Each graph space is one-dimensional.
The degrees of the representatives are $5$ and $3$,
respectively, so $S_Q(2)=8$ gives the characters $q^3$ and $q^5$.
\end{example}

\subsection{The induced bracket}
We now let $d$ vary. For each label we take the direct sum of
the filtered spaces over all dimensions at $J$. Recall that
$\lambda+\mu$ is obtained by adding corresponding parts at each
imaginary vertex, padding the partitions with zeros as needed.

We use the shuffle product of \cite[\S2.3, (31)--(32)]{JN}.
For polynomials of dimension vectors $d,d'$ this product sums
over all assignments of the roots to the two inputs with the given
dimensions. Each summand is the product of the two polynomials on
their assigned roots, multiplied by $\zeta_{ij}(\xi-\eta)$ for
every root $\xi$ of color $i$ in the first input and $\eta$ of
color $j$ in the second, where
\[ \zeta_{ij}(z)=\left(\frac{z-\hbar}{z}\right)^{\delta_{ij}}\prod_{\alpha:i\to j\text{ in }\overline Q}(-z-u_\alpha),\qquad u_{\alpha^*}=\hbar-u_\alpha\quad(\alpha\in Q_1). \]
Here $\delta_{ij}$ is the Kronecker delta. This shuffle product
differs from the commutative product in \eqref{eq:block}.

We twist the shuffle product by $(-1)^{\psi(d,d')}$, where
$\psi$ is the Euler form of $Q$ modulo two,
\[ \psi(d,d')=\sum_i d_i d'_i-\sum_{\alpha:i\to j\text{ in }Q}d_i d'_j\pmod 2. \]
Indeed $\psi(d,d')+\psi(d',d)\equiv(d,d')'\pmod2$ and $(d,d)'$
is even, as required in \cite[\S3.4.5]{JNperv}. Since BPS
cohomology is even, the BPS bracket is the ordinary commutator
for this twisted product \cite[\S3.7]{JN}.

\begin{proposition}\label{prop:bracket}
The BPS bracket satisfies
\[ [\cF_{\le\lambda},\cF_{\le\mu}]\subseteq\cF_{\le\lambda+\mu},\qquad [\cF_{<\lambda},\cF_{\le\mu}]\subseteq\cF_{<\lambda+\mu}. \]
It induces a Lie bracket on the direct sum of the layers in both
equivariant and ordinary BPS cohomology.
\end{proposition}
\begin{proof}
The first inclusion follows from the multiplicativity of the ambient filtration
\cite[Definition~5.26 and Proposition~5.28]{MW}, using the
largest partition at each real vertex. Indeed, at those vertices
all evaluations are specializations of the one with free roots.
We give the argument to determine which shuffles contribute on
the layers.

Evaluate a shuffle summand at the output label $\rho$. Every
denominator is nonzero in the fraction field, since distinct
strings have independent initial values and $\hbar\ne0$. If a
root from the second input is immediately followed on a string
by one from the first, the factor $\zeta_{ii}(\hbar)$ vanishes.
Thus in a nonzero summand the first input occupies an initial
segment of every string and the second occupies the rest.
At each $i\in I$, sort the lengths of the two sets of segments
separately and omit zero lengths. Denote the resulting labels by
$\eta$ and $\theta$. For every $s$ the sum of the $s$ largest
parts of $\rho_i$ is at most the sum of the $s$ largest parts of
$\eta_i$ and the $s$ largest parts of $\theta_i$. This gives
$\rho\le\eta+\theta$.

For inputs in $\cF_{\le\lambda},\cF_{\le\mu}$ a nonzero summand
requires $\eta\le\lambda$ and $\theta\le\mu$, so
$\rho\le\lambda+\mu$. If the first input lies in $\cF_{<\lambda}$,
then $\eta<\lambda$. A strict inequality between partial sums
persists under addition, so $\rho<\lambda+\mu$. The same
argument applies to the opposite product. Since the shuffle
products are polynomials over $R$, these vanishings give both
inclusions over $R$. Antisymmetry gives the analogous inclusion
for the second input, so the bracket descends to the layers.
The split exact sequences above give the same conclusions on the
ordinary fibers.
\end{proof}

At $\rho=\lambda+\mu$ we can compute the bracket directly from
the divided polynomials. Fix $i\in I$ and consider the first $s$
strings in the order of $\rho_i$. The first input occupies at
most $\sum_{a=1}^s\lambda_{i,a}$ positions on these strings, and
the second occupies at most $\sum_{a=1}^s\mu_{i,a}$. The two
bounds add to the total length of these strings, so both are
equalities for every $s$. Taking successive differences shows
that the first input occupies precisely the first $\lambda_{i,a}$
positions of string $a$, even when several strings have equal
lengths.

Let $f,g$ be the divided polynomials on the two equivariant layers
of dimension vectors $d,d'$. Choose a subset $S$ of the free
roots with $d_j$ roots of each color $j\in J$. Assign $S$ to the
first input and the remaining free roots to the second. Together
with the prescribed segments at $I$, this gives lists $U_S,V_S$
of roots for the two inputs. Write $B_S(f,g)$ for the product
of $D_\lambda f$ and $D_\mu g$ evaluated on these lists. For a
string with initial value $x_{i,a}$ we use the initial values
$x_{i,a}$ and $x_{i,a}+\lambda_{i,a}\hbar$ for the two segments,
omitting empty segments. With $i(\xi)$ the color of $\xi$, define
\[ C(f,g)=\sum_S B_S(f,g)\prod_{\xi\in U_S,\ \eta\in V_S}\zeta_{i(\xi)i(\eta)}(\xi-\eta). \]
For $C(g,f)$ we reverse the two inputs, including their labels
and dimensions. The divided polynomial of the bracket is
\[ \frac{(-1)^{\psi(d,d')}C(f,g)-(-1)^{\psi(d',d)}C(g,f)}{D_{\lambda+\mu}}. \]
Proposition~\ref{prop:bracket} and \eqref{eq:target} ensure that
the quotient is a polynomial. Reducing it modulo $R_+$ gives
the ordinary bracket.

For example, take $Q$ with a single arrow $\alpha:i\to j$ and
the generators $1$ at $i$ and $j$, in that order. With one root
at each vertex, write $z=\xi_i-\xi_j$. The two shuffle factors
are $-z-u_\alpha$ and $z-\hbar+u_\alpha$. The twist changes the
sign of the first one, so the commutator is $\hbar$. The divisor
in dimension $(1,1)$ is also $\hbar$, giving $1$ for the divided
bracket.

\subsection{Equivariant root operators}\label{sec:equivariant}
Fix $d_I\ne0$ and vary $e=d_J$. For a real vertex $i$, let
\[ D_i=\sum_{j\ne i}c_{ij}d_j,\qquad \eta_i(d)=(-1)^{d_i+\sum_{\alpha:j\to i}d_j}. \]
In this subsection sums and products over arrows refer to $Q$,
with parallel arrows counted separately. The number $D_i$ agrees with that of
Section~\ref{sec:action}. It is the valency of any vertex of color
$i$ in the graph on individual roots.

Let $\mathbf1_i$ be the constant polynomial $1$ in $\E_{\eps_i}$,
of cohomological degree zero. We use the bracket with $\mathbf1_i$
as the lowering operator. For the raising operator, choose a Chern
root $z$ of color $i$ and extract its highest allowed power.
Explicitly, for $p\in\E_d$ we define
\begin{equation}\label{eq:rawaction}
 \mathsf F_i p=[\mathbf1_i,p],\qquad
 \mathsf E_i p=\frac{\eta_i(d-\eps_i)}{\hbar}\,[z^{D_i-1}]p .
\end{equation}
We take $\mathsf E_i=0$ when $d_i=0$ or $D_i=0$. Symmetry makes
the choice of $z$ immaterial.

\begin{samepage}
\begin{theorem}\label{thm:lift}
The operators \eqref{eq:rawaction}, with weight $\Lambda-\alpha(e)$
on $\E_{(d_I,e)}$, define an $R$-linear action of $\g_P$ on
$\bigoplus_e\E_{(d_I,e)}$ by operators of cohomological degree
zero. This action preserves $\cF_U$ for every downset $U$.
For each label $\lambda$, divided evaluation followed by reduction
modulo $R_+$ and multiplication in dimension $e$ by
\[ (-1)^{\sum_{i\in J}e_i\kappa_i(\lambda)}M_e,\qquad \kappa_i(\lambda)=\sum_{\substack{\alpha:i\to j\\j\in I}}\ell(\lambda_j), \]
identifies the direct sum of the ordinary layers at $\lambda$
with the $\g_P$-module $\bigoplus_e V_e$ of Section~\ref{sec:action}.
On the direct sum over all $d_I\ne0$ the action is by derivations
of the BPS Lie bracket.
\end{theorem}
\end{samepage}
\begin{proof}
The label of $\mathbf1_i$ at $I$ is empty. Thus $\mathsf F_i$
preserves the filtration for principal downsets by
Proposition~\ref{prop:bracket}, and for all downsets by the sum
formula in Theorem~\ref{thm:main}. It has degree zero because the
bracket adds cohomological degrees.

For $\mathsf E_i$ suppose $d_i,D_i>0$. Then $|d|\ge2$ since the
core is nonempty. Taking all strings of length one in
\eqref{eq:wheel} gives $\hbar\mid p$. The singleton cut at $z$
gives $\deg_z p\le D_i-1$. Consider a product of edge differences
in the spanning set of the central zonotopal space that attains
this degree in $z$. Exactly one edge incident to $z$ lies in
the connected complement. Removing the leaf $z$ leaves that
complement connected, so the coefficient of $z^{D_i-1}$ belongs
to the central zonotopal space of the remaining graph. This
argument applies coefficientwise in the parameters to $p/\hbar$.

To check a wheel condition on the remaining roots, choose a tuple
of strings $\pi$ for $d-\eps_i$ and append $z$ as a singleton at
$i$. The extended evaluation is divisible by
$\hbar^{|d|-1}\mathcal B_\pi$, since all factors for $\pi$ occur
in the extended wheel product. This divisor is independent of
$z$, so it divides every coefficient in $z$. Dividing by $\hbar$
leaves the required power $\hbar^{|d|-2}$. By
Corollary~\ref{cor:suffices}, $\mathsf E_i p\in\E_{d-\eps_i}$.
Extraction commutes with all partial evaluations at $I$, so
$\mathsf E_i$ preserves the filtration. It lowers polynomial
degree by $D_i=S_Q(d)-S_Q(d-\eps_i)$ and therefore preserves
cohomological degree by Lemma~\ref{lem:full-image-grading}.

We next verify the Chevalley relations. Let $Y_j$ be the set of
output roots of color $j$ in $\mathsf F_i p$. Define the monic
polynomial of degree $D_i$
\[ P_i^+(z)=\prod_{\alpha:j\to i}\prod_{t\in Y_j}(z-t+\hbar-u_\alpha)\prod_{\alpha:i\to j}\prod_{t\in Y_j}(z-t+u_\alpha) \]
and let $P_i^-(z)=P_i^+(z-\hbar)$. Writing $p(\widehat z)$ for
$p$ evaluated on all output roots except $z$, we obtain from the
shuffle commutator
\begin{align*}
 \mathsf F_i p=\eta_i(d)\sum_{z\in Y_i}p(\widehat z)
 \bigg(&P_i^+(z)\prod_{t\in Y_i\setminus\{z\}}
                       \left(1-\frac{\hbar}{z-t}\right)
 -P_i^-(z)\prod_{t\in Y_i\setminus\{z\}}
                       \left(1+\frac{\hbar}{z-t}\right)\bigg).
\end{align*}
Indeed, making the arrow factors monic in the first product
contributes $(-1)^{D_i}$. This combines with
$(-1)^{\psi(\eps_i,d)}$ to give $\eta_i(d)$. In the second product
the factors are already monic and $(-1)^{\psi(d,\eps_i)}=\eta_i(d)$.

For $D_i>0$, compute $\mathsf E_i\mathsf F_i p$ by expanding at
infinity in one output root $x$ of color $i$. In the summand
$z=x$ the two terms of degree $D_i$ cancel. The coefficient of
$x^{D_i-1}$ in the parentheses is $\hbar D_i-2\hbar e_i$.
The shift of $P_i^+$ contributes $\hbar D_i$ and each of the
other $e_i$ roots contributes $-2\hbar$. The two signs $\eta_i(d)$
cancel. For $z\ne x$ the rational factors involving $x$ have
constant term one at infinity, while $p(\widehat z)$ has
$x$-degree at most $D_i-1$. Thus only those constant terms
contribute to the extraction. The signs in this order multiply
to $\eta_i(d)^2=1$, and in the reverse order to
$\eta_i(d-\eps_i)^2=1$. Hence these summands give
$\mathsf F_i\mathsf E_i p$ after extraction and division by $\hbar$.

For $i\ne j$ and $d_i,D_i>0$, adding a root of color $j$ increases
$D_i$ by $c_{ij}$. In both $P_j^\pm$ the factors involving the
chosen root $x$ of color $i$ have leading term
$(-1)^{c_{ij}}x^{c_{ij}}$. Only this term contributes at the new
bound $D_i+c_{ij}-1$. Its sign cancels the change of signs between
the two orders, since
\[ \eta_j(d)\eta_i(d+\eps_j-\eps_i)=(-1)^{c_{ij}}\eta_i(d-\eps_i)\eta_j(d-\eps_i). \]
If $i\ne j$ and $d_i=0$, both compositions vanish. When $D_i=0$
and $d_i>0$ the graph is disconnected, so $\E_d=0$. When
$D_i=d_i=0$, the same argument gives $\E_{d+\eps_i}=0$.
Together these computations yield
\[ [\mathsf E_i,\mathsf F_j]p=\delta_{ij}(D_i-2e_i)p=\delta_{ij}(\Lambda-\alpha(e))(\alpha_i^\vee)p. \]
The remaining Cartan relations follow from the weights.

Fix the dimensions away from $i$. By the characters of the layers
and the bound on the $i$-strings in Section~\ref{sec:action}, we
have $0\le e_i\le D_i$ whenever $\E_d\ne0$. Each cohomological
degree therefore gives a finite-dimensional $\mathfrak{sl}_2(i)$-module
over $\Q$ as $e_i$ varies. For $j\ne i$ the operator $\mathsf F_j$
maps one such module to another. In the space of linear maps
between them, it has weight $c_{ij}$ and is killed by
$\ad\mathsf E_i$. Hence
$(\ad\mathsf F_i)^{c_{ij}+1}\mathsf F_j=0$. The lowest weight
argument for $\mathsf E_j$ gives the other Serre relation.

We now compare the raising operators on the ordinary layers and
on the graph spaces. Take $e_i,D_i>0$ and write $D_{\lambda,e}$
for the divisor \eqref{eq:D} to indicate its dependence on $e$.
The ratio $D_{\lambda,e}/D_{\lambda,e-\eps_i}$ equals $\hbar$
times a polynomial in $z$ of degree
\[ \delta_i=\sum_{v\text{ in the core}}c_{i,i(v)}(k_v-1)=\deg_z M_e. \]
Indeed, each core string of length $k_v$ contributes $k_v-1$
linear factors per incident arrow by \eqref{eq:chisum}, and each
factor has negative leading coefficient precisely for arrows
leaving $i$. Thus the polynomial has leading coefficient
$(-1)^{\sum_{\alpha:i\to j,\ j\in I}(d_j-\ell(\lambda_j))}$.
For a divided polynomial $f$ in the layer, the cut at $z$ gives
$\deg_z f\le D_i-\delta_i-1$. In extracting $[z^{D_i-1}]$
from $D_{\lambda,e}f$, only this highest allowed power of $f$
can contribute. After division by $\hbar D_{\lambda,e-\eps_i}$
we obtain its coefficient times the leading sign above.

Let $\mathsf E_i^{\rm div}$ denote the raising operator transported
by divided evaluation and reduction modulo $R_+$. Its sign is
the product of the preceding sign and $\eta_i(d-\eps_i)$.
All factors of $M_e$ involving $z$ are monic in $z$. Comparing
with the sign $s_i(e-\eps_i)$ in Section~\ref{sec:action} gives
\[ M_{e-\eps_i}\mathsf E_i^{\rm div}=(-1)^{\kappa_i(\lambda)}E_i M_e. \]
Thus the sign in the theorem intertwines the raising operators.
On a finite-dimensional $\mathfrak{sl}_2(i)$-module the weights
and the raising operator determine the lowering operator. Indeed,
the difference of two such lowering operators would have weight
$-2$ and be killed by $\ad E_i$ in the endomorphism space, so it
must vanish. This proves the comparison for both operators.

Finally, weights add under the bracket and the Jacobi identity
gives the derivation identity for $\mathsf F_i$. Fix the two input
cohomological degrees and all input dimensions away from $i$.
The bracket maps the tensor product of the corresponding finite
$\mathfrak{sl}_2(i)$-modules to the module for the sums of these
degrees and dimensions. In the space of linear maps it has weight
zero and is killed by the lowering operator. Hence it is also
killed by the raising operator, which is the derivation identity
for $\mathsf E_i$.
\end{proof}

Together with Proposition~\ref{prop:bracket} and the character
calculation, Theorem~\ref{thm:lift} completes the proof of
Theorem~\ref{thm:main}. The bracket adds Kac degrees. In the
normalized grading, its degree is the sum of the input degrees plus
\[ \beta_\lambda+\beta_\mu-\beta_{\lambda+\mu}=\sum_{i\in I}\min(\ell(\lambda_i),\ell(\mu_i)). \]
In particular, if both labels have a part at the same imaginary
vertex, the bracket of two classes of normalized degree zero has
no component in that degree.

\section{Comparing quivers and dimensions}\label{sec:consequences}
We compare the \emph{normalized marked polynomials} and the
\emph{normalized Kac polynomials}
\[ \Phi_{Q,\lambda,e}(q)=q^{-\beta_\lambda}A_{Q,\lambda,e}(q),\qquad \overline A_{Q,d}(q)=q^{-\nu_Q(d)}A_{Q,d}(q). \]
Both belong to $\N[q]$ by Theorem~\ref{thm:graph}. All inequalities
between polynomials in this section are coefficientwise.

\subsection{Increasing arrow multiplicities}
\begin{proposition}\label{prop:monotone}
Suppose $Q'$ is obtained from $Q$ by adding arrows without changing
the set of imaginary vertices. Then
\[ \Phi_{Q',\lambda,e}\ge\Phi_{Q,\lambda,e},\qquad \overline A_{Q',d}\ge\overline A_{Q,d}. \]
\end{proposition}
\begin{proof}
The occurrence graph $G'$ for $Q'$ is obtained from $G$ by adding
edges on the same vertex set. Let $a$ be the number of new edges.
We multiply by the product of their differences, oriented as in
\eqref{eq:block}. This polynomial is $H_\gamma$-invariant, since
the increase in multiplicity within any type is even. Multiplying
a product in the definition of $\Psp(G)$ by the new factors
leaves its connected complement unchanged.

Consider one new arrow. If it joins an imaginary vertex to a real
one, each part of size $k$ at the former contributes $l$ new
factors when $l$ variables at the latter coincide. The required
order increases by only $(l-k)_+$. For two real vertices, groups
of sizes $l,l'$ give $ll'$ factors, and the order increases by
$ll'-\min(l,l')$. Arrows within $I$ leave the conditions unchanged.
Thus multiplication gives an injection
$\cK_\gamma\hookrightarrow\cK'_\gamma$ of degree $a$. Since
$b(G')=b(G)+a$, reversing degrees in \eqref{eq:mainformula} proves
the marked inequality. The shift
\begin{equation}\label{eq:excessparts}
 \beta_\lambda-\nu_Q(d)=
 \sum_{\substack{i\in I\\d_i>0}}(\ell(\lambda_i)-1)
\end{equation}
is independent of the arrow multiplicities. Summing the marked
inequalities with these shifts proves the second assertion.
\end{proof}

\begin{proposition}\label{prop:firstloop}
If $Q'$ is obtained from $Q$ by adding the first loop at a vertex
$j\in J$, then $A_{Q',d}(q)\ge q^{d_j}A_{Q,d}(q)$.
\end{proposition}
\begin{proof}
Extend each label by the column partition $(1^{d_j})$ at $j$.
The occurrence graph and the permutation group are unchanged.
We recover all the new diagonal conditions by taking only singleton
groups at $j$ in the old ones. Indeed, when $l$ variables of a
neighboring real color coincide, the exponent for each singleton
is $l-1$ per arrow. For a singleton and a core part it is zero.
Thus the old space is contained in the new one. The shift
$\beta_\lambda$ increases by $d_j$. Summing over the extended labels
and using positivity for all other labels gives the inequality.
\end{proof}

\begin{remark}
Suppose the diagonal orders in Proposition~\ref{prop:monotone}
do not increase, for instance if all new arrows lie within $I$.
The identity on polynomials then gives another inclusion. If we
add $a$ edges to the occurrence graph, this inclusion gives
$\Phi_{Q',\lambda,e}\ge q^a\Phi_{Q,\lambda,e}$.
\end{remark}

\subsection{A bound for stabilization}
The same comparison gives an explicit range in which increasing
a multiplicity leaves low coefficients unchanged. This concerns
individual labels and complements the limit results of
\cite{Hennecart,First}.

\begin{proposition}\label{prop:stab}
Let $r_i=d_i$ for $i\in J$ and $r_i=0$ otherwise. Fix $h\in\N$.
Increasing $c_{ij}$ for $i\ne j$ does not change the coefficients
through degree $h$ of any $\Phi_{Q,\lambda,e}$ or of $\overline A_{Q,d}$
once $c_{ij}\ge h+\max(1,r_i,r_j)$. The same conclusion holds for
increasing $g_i$ once $2(g_i-1)\ge h+1$.
\end{proposition}
\begin{proof}
Divide the central zonotopal space by the edge product $D_G$ of
Section~\ref{sec:bottom}. In normalized degree $l\le h$ the resulting
space is spanned by reciprocals of products of differences over
connected spanning subgraphs with $|V(G)|-1+l$ edges. Such a subgraph
has at most $s-1+l$ edges within any set of $s$ vertices. Indeed,
after contracting that set, at least $|V(G)|-s$ edges are needed for
connectivity. In particular, a subgraph uses at most $1+l$ copies of
any pair. The span of the fractions is therefore unchanged once each
affected multiplicity is at least $h+1$. The permutation group acts
on this span in the same way for both graphs.

Suppose now that $i$ is real. Set $a$ of its variables equal to
$Y$, and let $x$ be the variable of an occurrence of color $j$ and
length $k$. Here $k=1$ if $j$ is real. The specialization is defined
at generic values of the remaining variables because there are no
edges within color $i$. Applying the bound just proved to these
$a+1$ vertices shows that the pole at $Y=x$ has order at most $a+l$.
Since $c_{ij}\min(a,k)\ge a+h$, the required bound is automatic.
If $j$ is also real we interchange $i,j$ and apply the coprimality
argument of Section~\ref{sec:bottom} to obtain all the remaining
conditions for this pair. The orders for other pairs are unchanged.
This proves the assertion for each label. Summing with the
nonnegative shifts in \eqref{eq:excessparts} gives the ordinary
assertion.
\end{proof}

\subsection{Filtered injections on BPS cohomology}
We lift the two comparisons to equivariant BPS cohomology.
A filtered map $f$ is \emph{strict} if $f(\cF_U)=
\operatorname{im}(f)\cap\cF'_U$ for each downset $U$, where the
prime denotes the filtration on the target.

\begin{proposition}\label{prop:filteredarrow}
Suppose $Q'$ is obtained by adjoining $\alpha:i\to j$ with $i\ne j$.
Write $R'=R[u_\alpha]$ and use a prime for spaces associated to $Q'$.
The $R'$-linear map
\[ R'\otimes_R\E_d\ \longrightarrow\ \E'_d,\qquad 1\otimes E\longmapsto E\prod_{r=1}^{d_i}\prod_{s=1}^{d_j} (\xi_{j,s}-\xi_{i,r}-u_\alpha) \]
is a strict filtered injection of cohomological degree zero.
The induced injections on the layers have graded free cokernels.
In particular the map remains a strict filtered injection on
ordinary BPS cohomology.
\end{proposition}
\begin{proof}
The multiplier is symmetric within each color. When we translate
groups of roots independently, its degree in the translation variables
is the number of pairs of roots in the product that lie in different
groups. This is exactly the increase in the bound in \eqref{eq:perverse}.
For strings of lengths $a,b$ the exponent at shift $c$ is
\[ C_{a,b}(c)=\#\{(r,s):0\le r<a,\ 0\le s<b,\ s-r=c\} =\max(0,\min(a,b,c+a,b-c)). \]
Since $C_{a,b}(c)\ge\chi_{a,b}(c)$, the multiplier supplies the
additional factors required in \eqref{eq:wheel}.
Corollary~\ref{cor:suffices} therefore gives the map. Its polynomial
degree is $d_i d_j$, the increase in $S_Q(d)$, so it preserves
cohomological degree. The multiplier is nonzero after every partial
string evaluation over $R'$. Thus the inverse image of the target
subspace for any downset equals the source subspace for that downset.

After division as in \eqref{eq:target}, the multiplier has exponents
$C_{a,b}(c)-\chi_{a,b}(c)$ for pairs of strings in $\widehat\lambda$.
Their sum over $c$ is $\min(a,b)$ by \eqref{eq:chisum}. On the
ordinary fiber we obtain the product of the new edge differences,
up to a sign. This gives the injection of
Proposition~\ref{prop:monotone}.

To see that the cokernel on each layer is graded free, take a
homogeneous basis of the source. Its images are independent on the
ordinary fiber. Complete them to a homogeneous basis there and
lift the extra basis vectors homogeneously. By the graded Nakayama
lemma the resulting vectors generate the target over $R'$. Their
number is its rank, so they form a basis. For any downset choose a
linear extension of the order in which its labels come first.
Injectivity on the successive quotients after reduction implies
injectivity on the whole space and on the quotient by the downset.
This proves strictness on ordinary cohomology.
\end{proof}

\begin{samepage}
\begin{proposition}\label{prop:firstfiltered}
Suppose $Q'$ is obtained by adding a first loop $\alpha$ at
$j\in J$. Write $R'=R[u_\alpha]$.
The map
\[ R'\otimes_R\E_d\longrightarrow\E'_d,\qquad 1\otimes E\longmapsto E\prod_{1\le r<s\le d_j}\big((\xi_{j,r}-\xi_{j,s})^2-\hbar^2\big) \]
is a strict filtered injection raising Kac degree by $d_j$. Here we
extend each label by $(1^{d_j})$ at $j$. The map remains strict and
injective on ordinary cohomology.
\end{proposition}
\end{samepage}
\begin{proof}
Any string of length greater than one at $j$ makes the product zero.
For the partition $(1^{d_j})$ there is no new wheel factor, and the
multiplier is the new merging factor. The increase in each cut bound
is two per separated pair, so Corollary~\ref{cor:suffices} applies.
The polynomial degree increases by $d_j(d_j-1)$ while $S_Q(d)$
increases by $d_j^2$. Since $(1^{d_j})$ is minimal, extending the
labels of a downset gives a downset in the new order. The multiplier
is nonzero on these labels, proving strictness over $R'$. On each
such layer, division followed by reduction gives precisely the
inclusion of Proposition~\ref{prop:firstloop}.
The basis argument in Proposition~\ref{prop:filteredarrow} gives
graded free layer cokernels and strictness after reduction.
\end{proof}

\subsection{Increasing dimensions at imaginary vertices}
\begin{proposition}\label{prop:growth}
Suppose $d'\ge d$, the two vectors have the same support, and
$d'_J=d_J=e$. Then $\overline A_{Q,d'}\ge\overline A_{Q,d}$.
More precisely, at each occupied $i\in I$ increase the largest
part of $\lambda_i$ by $d'_i-d_i$ to obtain $\lambda_i^+$.
Then $\Phi_{Q,\lambda^+,e}\ge\Phi_{Q,\lambda,e}$.
\end{proposition}
\begin{proof}
Choose one occurrence of a largest part at each vertex where the
dimension increases. This identifies the old and new occurrences.
Each chosen part becomes the unique largest part of its color, so
the new permutation group is a subgroup of the old one. Only
multiplicities between core vertices can increase, and all diagonal
conditions become weaker or stay the same. We multiply by the
product of the new edge differences, oriented according to the new
types. This product is invariant under the new group, since each
new edge meets a chosen occurrence and the group fixes all such
occurrences. The argument of Proposition~\ref{prop:monotone} now
proves the marked inequality. The map $\lambda\mapsto\lambda^+$ is
injective and preserves the shift in \eqref{eq:excessparts}.
Summing over its image and using positivity gives the result.
\end{proof}

If we increase just one part, the normalized marked polynomial
eventually stabilizes. It suffices that the part be strictly larger
than all others of its color, at least as large as every adjacent
core part, and at least the dimension of every adjacent real vertex.
Further increases affect neither the graph nor its permutation group
nor any of the required orders.

\subsection{One varying dimension}
For loopless quivers, Zveryk studies stabilization at a fixed distance
from the highest degree along root strings \cite[Theorem~1.1]{Zveryk}.
We consider a fixed distance from $\nu_Q(d)$ as one dimension at an
imaginary vertex grows. Although the contribution of a partition
stabilizes when we increase its largest part, the number of partitions
also grows.

Fix $i\in I$ and all dimensions away from $i$. Write $d(n)$ for the
dimension vector with $d_i=n>0$. For $k\in\N$ set
\[ a_k(n)=[q^k]\overline A_{Q,d(n)},\qquad B_0=\max\big(\{k\}\cup\{d_j:j\ne i\}\big). \]
A \emph{quasipolynomial} of period $p$ is a function given by a
polynomial on each residue class modulo $p$. We use the standard
generating function criterion for quasipolynomials \cite[\S4.4]{Stanley}.

To describe the leading coefficient, form a quiver $Q^{(k)}$ by
replacing $i$ with $k+1$ vertices. Each has $g_i$ loops and the
same arrows to and from the other vertices as $i$ had. Join each
pair of copies by $2(g_i-1)$ arrows, oriented arbitrarily. Give
the copies pairwise distinct dimensions greater than $B_0$, leaving
all other dimensions fixed. Denote this dimension vector by $d^{(k)}$
and write $C_k=\overline A_{Q^{(k)},d^{(k)}}(0)$. By \cite{First}
this is the root multiplicity for the compression of $Q^{(k)}$
along $d^{(k)}$.

\begin{theorem}\label{thm:quasi}
For $n>(k+1)B_0$, the function $a_k(n)$ is a quasipolynomial of
degree at most $k$ and period dividing $\operatorname{lcm}(1,\ldots,k+1)$.
On each residue class the coefficient of $n^k$ is $C_k/(k!\,(k+1)!)$.
In particular, $C_k$ is independent of the chosen dimensions of
the copies.
\end{theorem}
\begin{proof}
By \eqref{eq:excessparts} only labels satisfying
$\sum_{j\in I,\,d_j>0}(\ell(\lambda_j)-1)\le k$ can contribute.
In particular, $\lambda_i$ has at most $k+1$ parts. Fix the
partitions at all other imaginary vertices and the parts of
$\lambda_i$ of size at most $B_0$. For the remaining parts fix only
the multiplicities $m_1,\ldots,m_s$ of their distinct sizes
$p_1>\cdots>p_s>B_0$, in that order. We claim that the contribution
of a label to $a_k(n)$ is independent of these sizes.

Indeed, the permutation group is fixed, and a part larger than
$B_0$ imposes no diagonal condition. Every pair involving at most
one such part has fixed edge multiplicity. Between two such parts
the multiplicity is either zero throughout or at least $2(B_0+1)$.
The argument with fractions in Proposition~\ref{prop:stab} shows
that changing these multiplicities has no effect through normalized
degree $k$. The shift in \eqref{eq:excessparts} is fixed as well.
Let $b$ be the sum of the fixed parts at $i$. Summing over the gaps
$p_a-p_{a+1}-1$ and $p_s-B_0-1$ gives
\begin{equation}\label{eq:gaps}
 \sum_{p_1>\cdots>p_s>B_0} X^{b+\sum_a m_a p_a}
 =\frac{X^{b+\sum_a m_a(B_0+s-a+1)}}
        {\prod_{a=1}^s(1-X^{m_1+\cdots+m_a})}.
\end{equation}
For $s=0$ the series is simply $X^b$. Thus $\sum_{n\ge1}a_k(n)X^n$
is a finite linear combination of series of the form \eqref{eq:gaps}.
The numerator degree minus the denominator
degree is $b+B_0\sum_a m_a\le(k+1)B_0$. Thus the polynomial part of each
partial fraction expansion contributes nothing for $n>(k+1)B_0$.
The exponents in the denominator are distinct integers between $1$
and $k+1$. All poles are roots of unity of order dividing
$\operatorname{lcm}(1,\ldots,k+1)$ and have multiplicity at most $s$.
The coefficients of $(1-\zeta X)^{-r}$ are
$\zeta^n\binom{n+r-1}{r-1}$, which gives the claimed period and degree.

Only $s=k+1$ can contribute to the coefficient of $n^k$. In that
case every large part occurs once, there are no small parts at $i$,
and each other occupied imaginary vertex has a single part.
For a given choice of distinct sizes, use those sizes as the
dimensions of the copies in $Q^{(k)}$. The graph, permutation group,
and diagonal conditions now agree with those for the label having
one part at every occupied imaginary vertex of $Q^{(k)}$.
Our original label has shift $k$ in \eqref{eq:excessparts}, so
only its normalized constant term enters $a_k(n)$. In the new
quiver only the corresponding label contributes to $C_k$.
Thus the weight in \eqref{eq:gaps} is $C_k$, independent of
the chosen sizes. The denominator is now
$\prod_{a=1}^{k+1}(1-X^a)$. Only $X=1$ has pole order $k+1$.
The coefficient of $(1-X)^{-k-1}$ in \eqref{eq:gaps} is
$1/(k+1)!$, and $\binom{n+k}{k}$ has leading coefficient $1/k!$.
\end{proof}

For one vertex with $g\ge2$ loops, the graph on the copies is complete
after suppressing parallel edges. The path basis of
Lemma~\ref{lem:residuepair} gives $C_k=k!$.
In particular, we recover the one-vertex case of the next-coefficient
formula of \cite[Theorem~6.1]{First}. We have
$a_1(n)=\lfloor(n-1)/2\rfloor$ for every $n\ge1$.
The partition $(n)$ contributes only to $a_0(n)$, and each partition
into two unequal parts contributes one to $a_1(n)$. Two equal parts
give zero there because the highest degree of the central space on
two vertices joined by a positive even number of edges is odd and
interchanging the vertices acts by $-1$ in that degree.

\begin{example}\label{ex:period}
Both the degree and the period in Theorem~\ref{thm:quasi} are sharp.
Take a vertex with one loop and one arrow to a real vertex, in
dimension $(n,1)$. For each partition $\lambda$ of $n$ the occurrence
graph is a star with the real vertex at its center. There are no
diagonal conditions and the central space consists of constants.
Thus $A_{Q,\lambda,1}=q^{\ell(\lambda)}$, so $a_k(n)$ counts
partitions of $n$ into exactly $k+1$ parts \cite[\S1.7]{Stanley}.
Subtracting one from each part and conjugating the resulting partition gives
\[ \sum_{n\ge1} a_k(n)X^n=\frac{X^{k+1}}{\prod_{r=1}^{k+1}(1-X^r)}. \]
The pole at $1$ has order $k+1$. Moreover, for each $1\le r\le k+1$
every primitive $r$th root of unity is a pole. An eventual
quasipolynomial of period $p$ and degree at most $k$ has generating
function with denominator dividing $(1-X^p)^{k+1}$, by summing over
residue classes. Thus every $r$ divides $p$, and the least period is
$\operatorname{lcm}(1,\ldots,k+1)$.
\end{example}

\section{Examples}\label{sec:examples}
For a fixed quiver we write $A_{\lambda,e}$ for $A_{Q,\lambda,e}$
and abbreviate it to $A_\lambda$ when $e$ is fixed. We denote the
complete multipartite graph with parts of sizes $a_1,\ldots,a_s$
by $K_{a_1,\ldots,a_s}$.

\subsection{When the diagonal conditions are vacuous}
Suppose every occupied real vertex has dimension one. Then
$\cK_\gamma=\Psp(G_\gamma)^{H_\gamma}$. This includes all quivers
with enough loops. For a connected graph, a \emph{break divisor}
is obtained by choosing a spanning tree and placing one chip at
one end of each edge outside the tree. The divisor records the
number of chips at each vertex. By \cite[Theorems~3.3 and 4.6]{RRT},
the rank of $\cL_\lambda$ is the number of $H_\gamma$-orbits of
break divisors on $G_\gamma$.

If no core part repeats within a color, the group is trivial and the
central Hilbert series formula \cite[(2.5)]{RRT} gives
$A_\gamma(q)=q^{\beta_\lambda}T_{G_\gamma}(1,q)$ for connected
$G_\gamma$. Here $T_G$ is the \emph{Tutte polynomial}. Its
specialization $T_G(1,q)$ is the sum of
$(q-1)^{|E(F)|-|V(G)|+1}$ over connected spanning subgraphs $F$
of $G$. When $J$ is empty, the symmetric quiver in
\cite[Theorem~4.4]{RRT} has $1+2k(g_i-1)$ loops at type $(i,k)$.
The arrow count in each direction between distinct types is the
corresponding edge multiplicity of $G_\gamma$. Its covering graph
is precisely $G_\gamma$.

There is also a chromatic interpretation of the coefficient in degree
$\beta_\lambda$ when no type repeats. Let $H$ be the simple graph obtained from
$G_\gamma$ by suppressing parallel edges, and let $\chi_H(t)$ be
its chromatic polynomial, which counts proper colorings with $t$
colors. Then
\[ [q^{\beta_\lambda}]A_\gamma(q)=(-1)^{|V(H)|-1}[t]\chi_H(t). \]
Indeed, in this content the only defining relations that can occur
are commutations for nonadjacent pairs. We thus obtain the component
of the positive part of the Kac--Moody algebra of $H$ in which
each generator occurs once. The identity follows from \eqref{eq:mainbottom} and
\cite[Corollary~1.2]{VV} by taking the linear coefficient.
For multiplicities with repeated imaginary generators, see the
multicoloring formulas of Arunkumar, Kus, and Venkatesh \cite{AKV}.
Chakraborty, Saha, and Venkatesh \cite{CSV} give formulas in terms
of characters when a single pair of vertices joins the real and
imaginary subdiagrams of a Borcherds--Kac--Moody algebra.

\begin{example}[Two incomparable labels]\label{ex:diamond}
Give two vertices one loop each, join them by a single arrow, and
take $d=(2,2)$. Write $\rho=(2)$ and $\sigma=(1,1)$. The labels
$(\rho,\sigma)$ and $(\sigma,\rho)$ are incomparable. The four
layers have the following characters.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 \toprule
 \text{label}&\text{occurrence graph}&\text{character}\\
 \midrule
 (\rho,\rho)&\text{two parallel edges}&q^2(1+q)\\
 (\rho,\sigma),\ (\sigma,\rho)&\text{a two-edge path}&q^3\ \text{each}\\
 (\sigma,\sigma)&K_{2,2}&q^4(1+q)\\
 \bottomrule
 \end{array}
\]
The two parallel edges give a central space spanned by $1$ and
the difference of the two variables. For a path only the constants
remain. From the four-cycle $K_{2,2}$ we may delete at
most one edge. Thus its central space consists of constants and
linear combinations of differences. Its degree-one invariants are
spanned by the difference of the two color averages. A break divisor
on the cycle consists of one chip on a vertex. The four divisors
form two orbits, one for each color, in agreement with the rank of
the layer at $(\sigma,\sigma)$. The two middle layers have equal
characters, but their principal downsets meet only at $(\sigma,\sigma)$.
\end{example}

\subsection{A single part at a vertex with loops}
Take two vertices joined by $m\ge1$ arrows. Give the first vertex
$g\ge1$ loops and leave the second real. Let the dimensions be
$(n,e)$ with $n\ge1$.
For $\lambda=(n)$ and $1\le e\le n$ there is no diagonal condition.
The graph is a star with $m$ parallel edges to each leaf.
Writing $x$ for the unique core variable, we obtain
\[ \cK_{(n),e}= \{f\in\Q[y_1-x,\ldots,y_e-x]^{\mathfrak S_e}: \deg_{y_a} f\le m-1\text{ for all }a\}. \]
Indeed, we may delete up to $m-1$ edges in each parallel class
independently. The monomial symmetric functions in these differences
are indexed by the partitions whose diagrams fit in a rectangle
of height $e$ and width $m-1$. Taking the complement and rotating
it through $180^\circ$ reverses the grading. The generating function
of these partitions is a \emph{Gaussian binomial coefficient}
\cite[Proposition~1.7.3]{Stanley}. We obtain
\[ A_{(n),e}(q)=q^{(g-1)n+1}\qbin{m+e-1}{e}_q,\qquad \qbin ab_q=\frac{(q;q)_a}{(q;q)_b(q;q)_{a-b}} . \]
For $n=e=2$ the summand is $q^{2g-1}\qbin{m+1}2_q$.
Hennecart computes the ordinary polynomial
for this dimension vector in \cite[\S3.3.2]{Hennecart}.

\subsection{A real vertex of dimension three}
Take $g=m=1$ and $(n,e)=(4,3)$. We can find every marked
coefficient by reflecting at the real vertex. The reflection
sends $3$ to $4-3=1$ and preserves $\Phi_{\lambda,e}$ by
Section~\ref{sec:support}. For $e=1$ the graph is the star of
Example~\ref{ex:period}. Hence $A_{\lambda,3}=q^{\ell(\lambda)}$.
By \eqref{eq:mainformula}, $K_\gamma(t)=t^{b(G_\gamma)}$ for
$e=3$, where $G_\gamma=K_{\ell(\lambda),3}$.

To see how much the diagonal conditions impose, we compare
$K_\gamma(t)$ with the Hilbert series
$K_\gamma^0(t)=\Hilb(\Psp(G_\gamma)^{H_\gamma};t)$ before imposing
them. A part of size one requires one factor when two real variables
coincide and two factors when all three coincide. A part of size
two requires one factor only when all three coincide. Both types
of conditions occur for $(2,1,1)$.
\[
\begin{array}{cclcc}
\toprule
 \lambda & L_\gamma+1 & K_\gamma^0(t) & K_\gamma(t) & A_\gamma(q)\\
\midrule
 (4)&1&1&1&q\\
 (3,1)&4&1+2t+3t^2&t^2&q^2\\
 (2,2)&4&1+t+2t^2&t^2&q^2\\
 (2,1,1)&7&1+2t+5t^2+6t^3+6t^4&t^4&q^3\\
 (1,1,1,1)&10&1+t+3t^2+4t^3+6t^4+5t^5+5t^6&t^6&q^4\\
\bottomrule
\end{array}
\]
For $(3,1)$ let $x$ be the variable of the part of size one, and
for $(2,2)$ let $x_1,x_2$ be the two core variables. The respective
spaces $\cK_\gamma$ are generated by
\[ \sum_{r<s}(y_r-x)(y_s-x),\qquad \frac16\sum_{r\ne s}(y_r-x_1)(y_s-x_2). \]
Both expressions are sums of edge products with connected complements.
On the triple diagonal the second polynomial gives
$(Y-x_1)(Y-x_2)$. On a pair diagonal the first is divisible by
$Y-x$, and on the triple it gives $3(Y-x)^2$. The two equal
characters in the table therefore arise from different conditions.

\subsection{Adjacent real vertices}
Return to the triangle of the introduction. Write $y_1,y_2$ and
$z_1,z_2$ for the variables at the two real vertices. For
$\lambda=(2)$ let $x$ be the core variable. The occurrence graph
is $K_{1,2,2}$. At $y_1=y_2=Y$ the condition is
\[ (Y-z_1)(Y-z_2)\mid f(x,Y,Y,z_1,z_2). \]
The same condition holds with $y$ and $z$ interchanged. On the
simultaneous diagonal we require the divisor $(Y-Z)^2$.
For $\lambda=(1,1)$ the graph is $K_{2,2,2}$. The first divisor
acquires $(Y-x_1)(Y-x_2)$ and the second acquires $(Z-x_1)(Z-x_2)$.
The order along $Y=Z$ is still two. We obtain
\[
\begin{array}{cccc}
\toprule
 \lambda& L_\gamma+1 & K_\gamma(t)& A_\gamma(q)\\
\midrule
 (2)&5&t^2+2t^3+3t^4&3q+2q^2+q^3\\
 (1,1)&9&t^4+2t^5+5t^6+4t^7&4q^2+5q^3+2q^4+q^5\\
\bottomrule
\end{array}
\]
Removing the loop leaves $K_{2,2,2}$ with the same permutation
group as for $(1,1)$. The additional conditions at $x_1=x_2$
reduce the Hilbert series to $t^6+2t^7$. Since $L_\gamma+1=7$,
the Kac polynomial is $q+2$.

We give two ways to check the calculation. For the Hilbert series
in both tables we can work directly with the graph spaces.
In each degree we average the products of edge differences with
connected complement over $H_\gamma$. The span of the averages
has dimension equal to the corresponding coefficient of
$K_\gamma^0(t)$. To impose a condition in \eqref{eq:wheel0},
specialize the variables of the two groups to $X$ and $X+u$,
respectively, leaving all others free. If the required order is
$a$, the coefficients of $u^0,\ldots,u^{a-1}$ define linear maps
on this span. The dimension of the common kernel for all pairs
of groups is the corresponding coefficient of $K_\gamma(t)$.

For the triangle we can also separate the two contributions in
Hua's formula. Write $X,Y$ for the variables at the real vertices
and $T_\rho=\TT_{(\rho,\rho)}(X,Y;q)$ for the framing series of
their one-arrow subquiver. Let $z$ mark a part of size one at the
looped vertex. Setting the other marking variables to zero and
dividing by $\ZZ_0$ gives, through degree two in $z$,
\[ 1+\frac{zT_{(1)}}{1-q^{-1}}+\frac{z^2T_{(1,1)}}{(1-q^{-1})(1-q^{-2})}. \]
In degree two the plethystic logarithm has a contribution from
$\psi_2$ as well as the ordinary logarithm. By \eqref{eq:marked},
\[ A_{(1,1)}(q)=[X^2Y^2]\left(\frac{q^3 T_{(1,1)}}{q^2-1}-\frac{q^2 T_{(1)}^2}{2(q-1)}-\frac{q^2\psi_2(T_{(1)})}{2(q+1)}\right). \]
For the one-part label we have $A_{(2)}(q)=q[X^2Y^2]T_{(2)}$.
In \eqref{eq:framing} we need only the partitions
$\varnothing,(1),(2),(1,1)$ at either vertex. Dividing by $\ZZ_0$
and taking the coefficient of $X^2Y^2$ gives
\[
\begin{array}{ccccc}
 &T_{(2)}&T_{(1,1)}&T_{(1)}^2&\psi_2(T_{(1)})\\
 \midrule
 {[X^2Y^2]}&3+2q+q^2&3+4q+5q^2+2q^3+q^4&10+4q+q^2&2+q^2 .
\end{array}
\]
Substitution gives the two marked coefficients in the introduction.

\subsection{A looped leaf attached to \texorpdfstring{$D_4$}{D4}}
Give the center of the $D_4$ quiver dimension two and each leaf
dimension one. Attach a fourth leaf of dimension two with one loop
by a single arrow to the center, as in \cite[Introduction]{First}.
Figure~\ref{fig:D4} shows the two occurrence graphs $K_{4,2}$ and
$K_{5,2}$. We compute both Hilbert series directly.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.95cm,y=.88cm,
  vertex/.style={circle,draw,fill=white,inner sep=1pt,minimum size=17pt,font=\small},
  core/.style={vertex,fill=blue!10,draw=blue!60!black}]
\foreach \r/\dx in {4/0,5/7}{
 \begin{scope}[xshift=\dx cm]
 \foreach \a in {1,...,\r}{
  \foreach \b in {1,2}{
   \draw[black!65] ({\a-(\r+1)/2},0) -- ({2*\b-3},1.6);
  }}
 \foreach \b in {1,2}{\node[vertex] at ({2*\b-3},1.6) {$y_\b$};}
 \foreach \a in {1,...,3}{\node[vertex] at ({\a-(\r+1)/2},0) {$x_\a$};}
 \node[core] at ({4-(\r+1)/2},0) {$x_4$};
 \ifnum\r=5 \node[core] at (2,0) {$x_5$};\fi
 \end{scope}}
\node at (0,-.77) {$\lambda=(2)$};
\node at (7.37,-.77) {$\lambda=(1,1)$};
\end{tikzpicture}
\caption{Occurrence graphs for $D_4$ with a looped leaf attached.
The shaded vertices come from the looped leaf. On the right the two
shaded vertices may be interchanged.}\label{fig:D4}
\end{figure}

Write $r=4$ or $5$ and set
$u_i=(y_1+y_2)/2-x_i$, $v=(y_1-y_2)/2$.
A set of edges of $K_{r,2}$ has connected complement precisely when
it contains at most one edge at each $x_i$ and misses both edges
at some $x_i$. The latter condition connects $y_1$ to $y_2$.
For each chosen set of indices we may therefore take the products
of $u_i\pm v$ with independent signs. Taking sums and differences
gives the following basis of the central space.
\[ v^a\prod_{i\in S}u_i,\qquad S\subseteq\{1,\ldots,r\},\quad a\ge0,\quad a+|S|\le r-1. \]
Indeed, to obtain $v^a$ one uses any $a$ further indices disjoint
from $S$. The $r+1$ difference coordinates are independent.

Invariance under interchanging $y_1,y_2$ forces $a$ to be even. For $r=4$ the test at
$v=0$ requires divisibility by $u_1u_2u_3$, leaving just this
monomial at $a=0$. At $a=2$ we may use the empty set or any
singleton, giving $t^2+5t^3$ in all. For $r=5$ the same test
requires all five factors, so nothing survives at $a=0$.
At $a=2$ the orbits of subsets of sizes $0,1,2$ under the
interchange of $x_4,x_5$ number $1,4,7$. The term $v^4$ gives one
more class. The series is $t^2+4t^3+8t^4$. Thus
\[ A_{(2)}=5q+q^2,\qquad A_{(1,1)}=8q^2+4q^3+q^4. \]

Theorem~\ref{thm:graph} identifies $5$ and $8$ as the dimensions of
the two components of $(\nn_Q^{\rm BB,+})_d$ in the corresponding
contents. In particular, $A^1_{Q,d}(0)=13$ by \eqref{eq:bsvid}.
The coefficient of $q^2$ in $A_{Q,d}$ is $9$, with one class from
$(2)$ and eight from $(1,1)$.

For comparison, the compression attaches a vertex of dimension
one to the center of $D_4$ by two arrows. Its Kac polynomial is
$5+8q+4q^2+q^3$ \cite[Example~3]{First}. Theorem~\ref{thm:support}
bounds the normalized summand for $(2)$ by this polynomial.
Including the second summand reverses the inequality. In this
example the three polynomials satisfy
\[ 5+q\ \le\ 5+8q+4q^2+q^3\ \le\ 5+9q+4q^2+q^3. \]

\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT 6.2 Astra to explore proof arguments and revise the exposition. The author takes full responsibility for the mathematical content.

\end{document}